\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm]{geometry}
\usepackage{amsmath,amssymb,graphicx,array,calc,booktabs,longtable,xcolor,hyperref}
\definecolor{ink}{RGB}{17,71,115}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Idris Ali Shaik}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newsavebox{\mathbox}
\newcommand{\fitmath}[1]{\sbox{\mathbox}{$\displaystyle #1$}\ifdim\wd\mathbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\mathbox}}\else\usebox{\mathbox}\fi}
\begin{document}
\begin{center}{\Large\bfseries Fermat’s $\lceil\ell^2/64\rceil$-wide search on $\ell$-bit semiprimes has critical prime-rank separation $\frac{\sqrt p}{\sqrt2\log 2}$ and limiting miss probability $\frac{1-2^{-\alpha/2}}{1-2^{-1/2}}$ at relative rank offset $\alpha/\ell$\par}\medskip Idris Ali Shaik\par\small

Independent researcher (unaffiliated) · shaikidris@apache.org · ORCID 0009-0009-9699-9712

20 December 2026\end{center}\textbf{Abstract.} Let \(p_i\) be the \(i\)th prime and let \(N=p_i p_{i+k}\) have \(\ell\) bits. We determine how often Fermat factorization finds the factors by testing the centers of the required parity through \(\lceil\sqrt N\rceil+\lceil\ell^2/64\rceil\). At fixed rank \(k\) and integer budget \(t\ge1\), at most \(k\lceil(\sqrt{2X}-\sqrt X)/(2\sqrt t)\rceil\) prime starts in \((X,2X]\) need more than \(t\) tests. For consecutive primes their number is \(O_\varepsilon(X^{0.07+\varepsilon}/\sqrt t)\), and the mean excess over one test is \(O_\varepsilon(X^{-259/300+\varepsilon})\). We prove an unconditional transition at rank \(c_*\sqrt{p_i}\), where \(c_*=(\sqrt2\log 2)^{-1}\). For \(0\le\alpha\le1\), put \(k=\lfloor c_*(1+\alpha/\ell)\sqrt{p_i}\rfloor\) and choose the starting prime uniformly among those giving an \(\ell\)-bit product. The miss probability is \((1-2^{-\alpha/2})/(1-2^{-1/2})+O(\ell^{-1})\). At \(\alpha=0\) it is \(O_\varepsilon(2^{-(4167/28024-\varepsilon)\ell})\) for every \(\varepsilon>0\). Rounding the scan width shifts the transition by a term depending on \(-\ell^2\bmod64\). At a specified moving coefficient \(c_*(1+32d_\ell/\ell^2)\), with \(d_\ell=1+((-\ell^2)\bmod64)/64\), the miss probability is of order \(\ell^{-3}\). Below the first Fermat step, the mean number of extra tests is \(O_{\kappa,\varepsilon}(K X^{-11173/14012+\varepsilon})\) for prime starts in \((X,2X]\) with ranks \(k(p)\le\min(K,(4-\kappa)\sqrt p/\log p)\). The proof expresses success as an exact count of primes in an interval beginning at \(p_i\). For a supplied rank coefficient, let \(B\) count the additional square tests after a midpoint prediction, with \(B=0\) on a hit. On every \(X^{3/4}\) block of prime starts each fixed moment of order \(1\le r\le r_0=1.241035\ldots\) of the largest \(B\) over positive ranks with coefficient at most \(\exp((\log X)^\nu)\) is \(O_{\nu,r,\varepsilon}(X^{-166/3503+\varepsilon})\) for fixed \(0<\nu<1/3\). Under RH every fixed positive moment is \(O(X^{-1/4+o(1)})\) for any \(X^{o(1)}\) coefficient cap. For a uniformly chosen pair of distinct primes in \((X,2X]\), the same bit-length search succeeds on a proportion of order \((\log X)/\sqrt X\).



\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{1. Introduction, setup, and main results}\label{1-introduction-setup-and-main-results}

Write \(2=p_1<p_2<\cdots\) for the primes and \(g_j=p_{j+1}-p_j\) for their gaps. In the family \(N=p_i p_{i+k}\), fixing the successor rank \(k\) fixes how many primes separate the factors, while their numerical distance still varies with the starting prime. Our question is how far Fermat\textquotesingle s search must go on these inputs. Theorem 1 counts the centers tested in a full scan. Theorem 2 gives the probability that a scan limited by the product bit length succeeds. Theorem 3 treats a separate test in which a specified rank coefficient predicts a single center.

For an odd semiprime \(N=pq\) with \(2<p<q\), Fermat\textquotesingle s method tests whether \(x^2-N\) is a square, beginning at \(x=\lceil\sqrt N\rceil\). The first factor midpoint is \(a=(p+q)/2\), where \(a^2-N=((q-p)/2)^2\). If \(N\equiv1\bmod4\), then \(p\equiv q\bmod4\) and \(a\) is odd. If \(N\equiv3\bmod4\), then \(a\) is even. We count only tests at centers of this parity and include the successful one.

Since \(p < q\) are distinct primes, \(\sqrt{N}\) is irrational and \(\lceil \sqrt{N} \rceil = \lfloor \sqrt{N} \rfloor + 1\). Whether \(a - \lceil \sqrt{N} \rceil\) is even or odd, \(\lfloor (a - \lceil \sqrt{N} \rceil) / 2 \rfloor = \lfloor (a - \sqrt{N}) / 2 \rfloor\). From \(a - \sqrt{pq} = (\sqrt{q} - \sqrt{p})^2 / 2\), the exact number of parity-compatible centers inspected through \((p, q)\) inclusive is

\[
T(p, q)
= 1 + \left\lfloor \frac{a - \lceil \sqrt{N} \rceil}{2} \right\rfloor
= 1 + \left\lfloor \frac{a - \sqrt{N}}{2} \right\rfloor
= 1 + \left\lfloor \frac{(\sqrt{q} - \sqrt{p})^2}{4} \right\rfloor.
\tag{1.1}
\]

In particular, for any integer budget \(t \ge 1\), Fermat factorization succeeds within \(t\) parity-compatible checks if and only if

\[
q < (\sqrt{p} + 2\sqrt{t})^2 = p + 4t + 4\sqrt{tp}.
\tag{1.2}
\]

At \(t = 1\), a single check factors \(N = pq\) whenever \(q - p < 4\sqrt{p} + 4\). Classical deterministic analyses express \(T(p, q)\) in terms of the numerical factor difference \(\Delta = q - p\); see De Weger (\href{https://doi.org/10.1007/s002000100088}{\emph{AAECC} \textbf{13} (2002), §§2--3}). When \(q = p_{i + k}\) is instead prescribed by its \textbf{prime-rank separation} \(k \ge 1\) from \(p = p_i\), the numerical span becomes a moving sum of \(k\) consecutive prime gaps,

\[
\Delta_k(p_i) = p_{i + k} - p_i = \sum_{j = 0}^{k - 1} g_{i + j},
\tag{1.3}
\]

while the quantity inside the last floor in (1.1) is \(\Delta_k(p_i)^2/[4(\sqrt q+\sqrt p)^2]\). It is at most \(\Delta_k(p_i)^2/(16p)\) and is asymptotic to that bound when \(q-p=o(p)\). Unsubscripted logarithms throughout this paper are natural.

The square-root coordinate in (1.1) gives a finite tail bound at every rank.

\textbf{Proposition 1 (Finite-\(X\) tail bound).} \emph{For every real \(X>2\) and all integers \(k,t\ge1\), put \(z=(\sqrt{2X}-\sqrt X)/(2\sqrt t)\). Then} \[
 \#\{X<p_i\le 2X:T(p_i,p_{i+k})>t\}
 \le \min\{\pi(2X)-\pi(X),\ k\lceil z\rceil\}.                  \tag{1.4}
\]

\emph{Proof.} Split the indices of the primes in \((X,2X]\) into their \(k\) residue classes modulo \(k\). In any nonempty class the next index in that class is \(i+k\). By (1.1), a start with \(T>t\) consumes at least \(2\sqrt t\) of length in the square-root coordinate. The successive spans with both endpoints in the block have disjoint interiors and total length strictly less than \(\sqrt{2X}-\sqrt X\), since the first prime exceeds \(X\). Hence at most \(\lceil z\rceil-1\) of them have \(T>t\), including when \(z\) is an integer. Only the last start of the class can have its partner outside the block. Summing over the nonempty classes and also counting all starting primes gives (1.4). \(\square\)

For increasing real points in the square-root coordinate, the factor \(k\lceil z\rceil\) can be attained. Place \(\lceil z\rceil\) clusters, each consisting of \(k\) points, inside \((\sqrt X,\sqrt{2X}]\) at successive levels separated by slightly more than \(2\sqrt t\). This fits since \(\lceil z\rceil-1<z\). Place one further cluster beyond the right endpoint at the same separation. With sufficiently narrow clusters every in-block point has its \(k\)th successor at distance at least \(2\sqrt t\).

Counting lengths in the original coordinate gives the upper bound \(k+\lfloor kX/(4\sqrt{Xt}+4t)\rfloor\), since an elementary prime gap belongs to at most \(k\) internal spans. For \(k=t=1\), (1.4) improves its leading coefficient of \(\sqrt X\) from \(1/4\) to \((\sqrt2-1)/2\).

For consecutive primes, a large-gap estimate gives a sharper asymptotic comparison. By (1.2), each start with \(T(p_i,p_{i+1})>t\) has \(g_i\ge4\sqrt{p_i t}+4t\). Järviniemi\textquotesingle s Theorem 1.1 bounds the sum of all \(g_i\ge\sqrt X\) with \(X\le p_i\le2X\) by \(O_\varepsilon(X^{0.57+\varepsilon})\). Dividing by \(4\sqrt{Xt}+4t\) gives \[\fitmath{\#\{X<p_i\le2X:T(p_i,p_{i+1})>t\}\ll_\varepsilon X^{0.07+\varepsilon}/\sqrt t}\] uniformly for integers \(t\ge1\). Ray's preprint reports a large-gap sum of order \(O_\varepsilon(X^{0.5575+\varepsilon})\) on this same dyadic range. This estimate would give \(0.0575\) in place of \(0.07\). \href{https://arxiv.org/html/2212.10965v2\#S1}{Järviniemi, Theorem 1.1} · \href{https://doi.org/10.2139/ssrn.7591818}{Ray, preprint abstract}

At higher ranks, the span in (1.3) may be long even when its individual gaps are small. We control its contribution to the untruncated mean using prime-gap moments and exceptional-set estimates for primes in short intervals.

\subsubsection*{Theorem 1. Unconditional mean Fermat work across the prime-rank spectrum}\label{theorem-1-unconditional-mean-fermat-work-across-the-prime-rank-spectrum}

\emph{Let \(p = p_i\) be chosen uniformly at random from the primes in \((X, 2X]\) with \(X \ge 3\), and set \(q = p_{i + k(p)}\) for an integer rank rule \(k(p) \ge 1\) (allowing \(q > 2X\)). As \(X \to \infty\), the untruncated mean \(\mathbb{E}[T(p, q)]\) satisfies the following unconditional estimates:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Ranks below the first step.} \emph{Fix \(0<\kappa<4\). If \(1\le k(p)\le K(X)\) and \(k(p)\le(4-\kappa)\sqrt p/\log p\) at each prime start, then} \[
  \mathbb{E}[T(p,q)]=1+O_{\kappa,\varepsilon}\!\left(K(X)X^{-11173/14012+\varepsilon}\right)
  \tag{1.5}
  \] \emph{for every \(\varepsilon>0\). The same upper bound on the excess holds for \(\mathbb E[(T-1)^r]\) for every fixed \(1\le r\le r_0=686463397/553137712\), with the constant also depending on \(r\). Under RH the mean excess over one is \(O_\kappa(K(X)X^{-1}(\log X)^3\log\log X)\).}

  \emph{The following bound improves the mean estimate at small ranks and allows higher moments. For any \(1\le k(p)\le K\le X^{1/20}\) and every fixed real \(r\ge1\),} \[
  \mathbb E[(T-1)^r]\ll_{r,\varepsilon}
     K^{2r}X^{-87/100+\varepsilon}
      +K X^{-93/100+(2r-1)/15+\varepsilon}.
  \tag{1.5a}
  \] \emph{In particular, for bounded ranks the mean excess is \(O_{K,\varepsilon}(X^{-259/300+\varepsilon})\). The excess tends to zero in \(r\)th mean for \(1\le r<299/40\) at bounded ranks and for \(1\le r<71/10\) uniformly through \(K=X^{1/20}\).}
\item
  \textbf{Discrete step-ladder ranks.} \emph{Fix \(c > 0\) with \(c^2 / 16 \notin \mathbb{Z}\), and set \(k(p) = \lfloor c \sqrt{p} / \log p \rfloor\). Then for every \(\varepsilon > 0\),} \[
  \mathbb{E}[T(p, q)] = 1 + \left\lfloor \frac{c^2}{16} \right\rfloor + O_{c, \varepsilon}\!\left(X^{-4167/14012 + \varepsilon}\right).
  \tag{1.6}
  \] \emph{The same \(1 + O_{\kappa, \varepsilon}(X^{-4167/14012 + \varepsilon})\) bound holds uniformly for every rank rule satisfying \(1 \le k(p) \le \lfloor (4 - \kappa)\sqrt{p} / \log p \rfloor\) with fixed \(\kappa \in (0, 4)\). At a boundary value \(c^2 / 16 = m \in \mathbb{Z}_{\ge 1}\), \(m - O_{c, \varepsilon}(X^{-4167/14012 + \varepsilon}) \le \mathbb{E}[T(p, q)] \le m + 1 + O_{c, \varepsilon}(X^{-4167/14012 + \varepsilon})\).}
\item
  \textbf{Logarithmic and power-rank continuum.} \emph{Fix \(c > 0\). For \(k(p) = \lfloor c \sqrt{p} (\log p)^{-\gamma} \rfloor\) with fixed \(\gamma < 1\),} \[
  \mathbb{E}[T(p, q)] = \frac{c^2}{16} (\log X)^{2 - 2\gamma} + O_{c, \gamma}\!\left((\log X)^{1 - 2\gamma} + 1\right).
  \tag{1.7}
  \] \emph{For \(k(p) = \lfloor c p^\beta \rfloor\) with fixed \(1/2 \le \beta < 1\),} \[
  \mathbb{E}[T(p, q)]
  = \left(\frac{c^2 (2^{2\beta} - 1)}{32\beta} + O_{c, \beta}\!\left(\frac{1}{\log X}\right)\right) X^{2\beta - 1} (\log X)^2.
  \tag{1.8}
  \] \emph{Moreover, when \(17/30 < \beta < 1\), the exceptional set is empty for large \(X\) and \(T(p_i, p_{i + \lfloor c p_i^\beta \rfloor}) = (c^2 / 16 + o(1)) p_i^{2\beta - 1} (\log p_i)^2\) holds pointwise for every prime \(p_i \in (X, 2X]\).}
\end{enumerate}

Each parity-compatible center test performs integer arithmetic on \(O(\log X)\)-bit operands, so throughout the regime \(k(p) \ll \sqrt{p} (\log p)^{O(1)}\) the expected bit complexity of ordinary Fermat factorization to completion is polynomial in \(\log X\).

For the bounded scan let \(\ell=\lfloor\log_2 N\rfloor+1\) be the product bit length. The search inspects all parity-compatible centers in \([\lceil\sqrt N\rceil,\lceil\sqrt N\rceil+W_\ell]\), with

\[
W_\ell = \left\lceil \frac{\ell^2}{64} \right\rceil = \frac{\ell^2 + r(\ell)}{64},
\qquad r(\ell) = (-\ell^2) \bmod 64.
\tag{1.9}
\]

Under the Riemann hypothesis, Carneiro, Milinovich and Soundararajan\textquotesingle s Theorem 5 gives \(p_{i+1}-p_i\le(22/25)\sqrt{p_i}\log p_i\) for \(p_i>3\), which puts each such consecutive-prime product inside the prefix. Their Theorem 3 gives a rank range as well. For rank coefficient \(1/10\), their bound (1.13) puts the infimum of admissible length coefficients below \((21/25)(1+2/10)=126/125\). By monotonicity, the interval of length \((101/100)\sqrt p\log p\) contains at least \(\lfloor\sqrt p/10\rfloor\) successors for every sufficiently large \(p\). This length lies below the cutoff (1.11), since \(101/100<1/(\sqrt2\log2)\). \href{https://arxiv.org/pdf/1708.04122\#page=5}{Carneiro--Milinovich--Soundararajan, Theorems 3 and 5}

Alpöge announced a Lean proof of RH, for which Sutherland records the verification. The announced result would give the RH corollaries here unconditionally. The unconditional conclusions of Theorems 1--3 use the short-interval estimates in §3. \hyperref[f-alpoge]{Alpöge} · \hyperref[f-sutherland]{Sutherland}

Comparing the window span \(\sqrt{8 W_\ell p} \sim \frac{\ell}{2\sqrt{2}}\sqrt{p}\) with the typical rank-\(k\) prime span \(k \log p \sim \frac{\ell \log 2}{2} k\) singles out the critical rank constant

\[
c_* = \frac{1}{\sqrt{2}\log 2} = 1.0201394465\ldots .
\tag{1.10}
\]

Our second main result determines the exact integer endpoint of this prefix within each bit-length cell \(2^{\ell - 1} \le pq < 2^\ell\), the unordered-pair coverage in \((X, 2X]\), the unconditional \(1/\ell\) scaling-window transition around \(c_*\), the expected post-window Fermat work on misses, and the finite-\(\ell\) phase shift induced by the residue \(r(\ell)\) in (1.9).

\subsubsection*{Theorem 2. Unconditional bit-cell phase transition and mod-64 quantization}\label{theorem-2-unconditional-bit-cell-phase-transition-and-mod-64-quantization}

\emph{For each integer bit length \(\ell \ge 4\), put \(W_\ell = \lceil \ell^2 / 64 \rceil\), \(u_\ell = W_\ell + 1 = \ell^2 / 64 + d_\ell\) with \(d_\ell = 1 + r(\ell) / 64 \in [1, 2)\), and}

\[
Q_\ell(p) = p + 2u_\ell + \left\lfloor \sqrt{8 u_\ell p - 1} \right\rfloor.
\tag{1.11}
\]

\emph{For an odd prime \(p\) and odd prime \(q > p\) with \(2^{\ell - 1} \le pq < 2^\ell\), the prefix \([\lceil \sqrt{pq} \rceil, \lceil \sqrt{pq} \rceil + W_\ell]\) contains \((p + q) / 2\) if and only if \(q \le Q_\ell(p)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Unordered prime-pair coverage.} \emph{When \(\{p, q\}\) is sampled uniformly from all unordered pairs of distinct primes in \((X, 2X]\), the fraction factored by this prefix is asymptotically} \[
  \left(\frac{4 c_*}{3}(2^{3/2} - 1) + o(1)\right) \frac{\log X}{\sqrt{X}}
  \qquad (X \to \infty).
  \tag{1.12}
  \]
\item
  \textbf{Bit-cell scaling window and critical decay.} \emph{Take \(0\le\alpha\le1\). In parts 2 and 3 let \(\ell\) tend to infinity through the integers. For all sufficiently large \(\ell\), set \(k_\ell(p) = \lfloor c_*(1 + \alpha / \ell)\sqrt{p} \rfloor\), and let \(\Pr_\ell\) denote the uniform distribution on the bit-cell cohort \(\mathcal{S}_\ell(\alpha) = \{p_i > 2 : 2^{\ell - 1} \le p_i p_{i + k_\ell(p_i)} < 2^\ell\}\). Define} \[
  \Phi_{\mathrm{cell}}(\alpha) = \frac{1 - 2^{-\alpha / 2}}{1 - 2^{-1/2}},
  \qquad
  t_\ell(\alpha) = \ell\!\left(1 - \frac{\sqrt{1 + 64 d_\ell / \ell^2}}{1 + \alpha / \ell}\right)
  = \alpha - \frac{\alpha^2 + 32 + r(\ell) / 2}{\ell} + O(\ell^{-2}),
  \tag{1.13}
  \] \emph{and put \(v_\ell(\alpha) = \max(0, \min(1, t_\ell(\alpha)))\) and \(Z = 2^{\ell / 2}\). For every fixed \(A>0\), uniformly in \(0\le\alpha\le1\) with the cohort chosen at that \(\alpha\),} \[
  \Pr_\ell(\mathrm{miss})
  = \frac{\operatorname{li}(Z) - \operatorname{li}(Z 2^{-v_\ell(\alpha) / 2})}{\operatorname{li}(Z) - \operatorname{li}(Z / \sqrt{2})} + O_A(\ell^{-A})
  = \Phi_{\mathrm{cell}}(\alpha) + O(\ell^{-1}).
  \tag{1.14}
  \] \emph{At \(\alpha=0\) the miss fraction is \(O_\varepsilon(2^{-(4167/28024-\varepsilon)\ell})\). For the separate nominal rule \(k(p)=\lfloor c\sqrt p\rfloor\), take \(\ell\) sufficiently large depending on the fixed \(c>0\), so the cohort is nonempty and its ranks are positive. The same bound, with a constant depending on \(c\), holds when \(c<c_*\). For fixed \(c>c_*\) it bounds the success fraction.}
\item
  \textbf{Expected post-window excess.} \emph{Write \(U(p, q)\) for the number of additional parity-compatible centers beyond \(\lceil \sqrt{pq} \rceil + W_\ell\) inspected if Fermat factorization continues to \((p + q) / 2\) (with \(U = 0\) on a hit). Under \(\Pr_\ell\), unconditionally,} \[
  \mathbb{E}_\ell[U]
  = \frac{\ell}{64} \int_0^\alpha \Phi_{\mathrm{cell}}(s)\,ds + O(1)
  = \frac{\ell}{64} \cdot \frac{\alpha - 2(1 - 2^{-\alpha / 2}) / \log 2}{1 - 2^{-1/2}} + O(1),
  \tag{1.15}
  \] \emph{and at \(\alpha=0\), \(\mathbb E_\ell[U]=O_\varepsilon(2^{-(4167/28024-\varepsilon)\ell})\).}
\end{enumerate}

\protect\phantomsection\label{modular-center-filter}{}

\textbf{Quadratic-residue filtering.} For a fixed odd squarefree \(M\) coprime to \(N=pq\), retain only centers \(x\) for which \(x^2-N\) is a square, including zero, modulo every prime dividing \(M\). The factor midpoint always passes, so a prefix ending at the same integer has exactly the success event (1.11). Among any \(J\) consecutive parity-compatible centers, the number retained is \[\fitmath{J\prod_{\substack{s\mid M\\s\text{ prime}}}\frac{s+(\frac{N}{s})}{2s}+O(M).}\] For each prime \(s\mid M\), we have \(\sum_{x\bmod s}(\frac{x^2-N}{s})=-1\) by counting \((x-y)(x+y)=N\), and \(x^2=N\) has \(1+(\frac{N}{s})\) roots. The Chinese remainder theorem gives the product, and a step of two visits every residue modulo \(M\) in a complete period. The incomplete period costs at most \(M\). In particular the exact bit-cell miss law survives the filter. Estimating a multiplicative change in mean excess work would require the distribution of residues and scan lengths on the prime pairs contributing that excess.

\textbf{Corollary (a moving critical coefficient).} Put \(\alpha_\ell=32d_\ell/\ell\) in the rank rule of Theorem 2, so its coefficient is \(c_\ell=c_*(1+32d_\ell/\ell^2)\). The exact expression in (1.13) gives \(t_\ell(\alpha_\ell)=512d_\ell^2/\ell^3+O(\ell^{-5})\). On its own product-bit cohort, \[\fitmath{\Pr_\ell(\mathrm{miss})=\frac{256\log 2}{1-2^{-1/2}}\,\frac{d_\ell^2}{\ell^3}+O(\ell^{-4}).}\] At the exact coefficient \(c_*\sqrt{1+64d_\ell/\ell^2}\), (1.14) gives \(O_A(\ell^{-A})\) for each fixed \(A>0\).

Equation (1.11) decides success for an individual product. The transition point \(t_\ell(\alpha)\) in (1.13) is the crossing of the smooth prime count, and (1.14) quantifies the resulting law over the bit cell. The optimal decay rate of the miss probability at \(\alpha=0\) remains open.

At the critical rank \(c_*\sqrt p\), the correction \((\log_2 N)^2/64\) predicts the displacement of the midpoint from \(\sqrt N\). The next theorem counts the intervals in which this prediction succeeds at every prime. It also allows the rank coefficient to vary. Section 5.5 determines which products can be reached by searching a whole interval of coefficients when the rank is unknown.

\subsubsection*{Theorem 3. Simultaneous midpoint prediction and mean restart cost}\label{theorem-3-simultaneous-midpoint-prediction-and-mean-restart-cost}

\emph{Fix \(0<\nu<1/3\). Write \(L=\log X\), \(S=\exp(L^\nu)\) and \(\theta_0=9845/14012\). For a prime \(p=p_i\) and a specified \(0<c\le S\), put \(k=\lfloor c\sqrt p\rfloor\). Whenever \(k\ge1\), let \(q_c=p_{i+k}\) and \(a_c=(p+q_c)/2\). Given \(N=pq_c\), round \(z_c(N)=\sqrt N+c^2(\log N)^2/32\) to the nearest integer of the parity determined by \(N\bmod4\), taking the larger integer at a tie. Denote it by \(\widehat a_c(N)\). The three-center test inspects \(\widehat a_c(N)-2\), \(\widehat a_c(N)\) and \(\widehat a_c(N)+2\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{All primes in a window.} \emph{For \(0\le H\le X\), let \(\mathcal W(X,H)\) be the set of \(x\in[X,2X]\) such that some prime \(p\in(x,x+H]\) and some allowed \(c\) with \(k\ge1\) have \(\widehat a_c(pq_c)\ne a_c\). Writing \(|\cdot|\) for Lebesgue measure, for every \(\varepsilon>0\) we have} \[
  |\mathcal W(X,H)|+\#(\mathcal W(X,H)\cap\mathbb Z)
  \ll_{\nu,\varepsilon} X^{\theta_0-1/2+\varepsilon}(H+\sqrt X).
  \tag{1.16}
  \] \emph{Hence for \(H=X^\gamma\) and \(0\le\gamma<3/2-\theta_0=11173/14012\), a proportion tending to one of window positions has exact hits at every prime and every allowed coefficient simultaneously. The same conclusion holds with \(x\) chosen uniformly among the primes in \((X,2X]\).}
\item
  \textbf{Cost of a miss.} \emph{Choose \(p\) uniformly among the primes in \((X,2X]\). After testing \(\widehat a_c(pq_c)\) once, restart the parity-compatible Fermat scan on a miss. Let \(B(p,c)\) denote the number of additional square tests, equal to \(T(p,q_c)\) on a miss and zero on a hit. For each fixed \(1\le r\le r_0\) and every \(\varepsilon>0\),} \[
  \mathbb E_p\!\left[\sup_{\substack{0<c\le S\\\lfloor c\sqrt p\rfloor\ge1}}
  B(p,c)^r\right]\ll_{\nu,r,\varepsilon} X^{\theta_0-1+\varepsilon}.
  \tag{1.17}
  \] \emph{In particular the mean total is \(1+O_{\nu,\varepsilon}(X^{-4167/14012+\varepsilon})\) even if the specified coefficient varies with the starting prime. For \(u\ge1\), Markov\textquotesingle s inequality bounds the probability that any allowed coefficient incurs at least \(u\) additional tests by \(O_{\nu,\varepsilon}(X^{\theta_0-1+\varepsilon}u^{-r_0})\).}
\end{enumerate}

The endpoint in (1.5) and (1.17) is \[\fitmath{r_0=\frac{686463397}{553137712}=1.2410352469\ldots .}\] The supremum uses the same positive ranks and the same cap \(S=\exp((\log X)^\nu)\). \hyperref[restart-moment-endpoint]{Endpoint calculation after Lemma 3} · \hyperref[54-simultaneous-predictions-on-growing-intervals]{Restart summation}

\textbf{Corollary (prime starts in a prescribed block).} Fix \(\theta_0<\gamma\le1\). For every \(r,\nu,\varepsilon\) in the preceding range and \(p\) uniform among the primes in \((X,X+X^\gamma]\), the left side of (1.17) is \(O_{\nu,r,\gamma,\varepsilon}(X^{\theta_0-\gamma+\varepsilon})\). At \(\gamma=3/4\) the mean total is \(1+O_{\nu,\varepsilon}(X^{-166/3503+\varepsilon})\). In particular, a proportion tending to one of the prime starts in every such block succeeds simultaneously for all admissible coefficients.

For comparison, a window of length \(X^{3/4}\) contains \(\sim X^{3/4}/\log X\) primes uniformly by Guth and Maynard\textquotesingle s Corollary 1.3. The proportion of windows in which even one of these primes misses for an allowed coefficient is \(O_{\nu,\varepsilon}(X^{-166/3503+\varepsilon})\). Exact prediction at \(c=c_*\) for every sufficiently large prime remains open. \hyperref[54-simultaneous-predictions-on-growing-intervals]{Proof in §5.4} · \href{https://arxiv.org/html/2405.20552v2\#S1}{Guth and Maynard, Corollary 1.3}

\textbf{Corollary (single-center prediction from RH).} Let \(B(p,c)\) count the additional square tests after the single prediction in Theorem 3. Take \(L=\log X\), \(S=S(X)\ge1\) with \(S^3L^3=o(\sqrt X)\), and \(X^\gamma\le J\le X\) for fixed \(1/2<\gamma\le1\). With \(p\) uniform among the primes of the prescribed interval \((X,X+J]\), the Riemann hypothesis gives, for each fixed \(r>0\), \[
\mathbb E_p\!\left[\sup_{\substack{0<c\le S\\\lfloor c\sqrt p\rfloor\ge1}} B(p,c)^r\right]
\ll_{r,\gamma} \frac{\sqrt X}{J}\,S^{3+2r}L^{8+2r}. \tag{1.18}
\] In particular, every \(X^{3/4}\) block has mean total cost \(1+O(X^{-1/4+o(1)})\) for a supplied coefficient in any range \(0<c\le S=X^{o(1)}\) of positive ranks. For \(S=X^\kappa\) the mean total still tends to one if \(0\le\kappa<1/20\). In the exact \(\ell\)-bit cohort at \(c=c_*\) the probability of missing the single rounded center is \(O(\ell^8 2^{-\ell/4})\). The prefix in Theorem 2 has miss probability \(O(\ell^5 2^{-\ell/4})\) and the post-prefix excess has \(r\)th moment \(O_r(\ell^{5+2r}2^{-\ell/4})\). Appendix B gives an explicit constant for the three-center test. \hyperref[single-center-rh-proof]{Proof of (1.18)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{2. Comparison with earlier work}\label{2-comparison-with-earlier-work}

Table 1 compares the finite tail bound and the three main theorems with earlier results on Fermat factorization and the distribution of primes.

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Source
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Quantity / input ensemble
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Hypothesis
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Scale / bound
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
De Weger (\href{https://doi.org/10.1007/s002000100088}{\emph{AAECC} 2002}) & Deterministic Fermat checks for comparable factors \(q\asymp p\) with numerical span \(\Delta = q - p\) & Unconditional & \(\asymp 1 + \Delta^2 / \sqrt{N}\) \\
Heath-Brown (\href{https://doi.org/10.1112/jlms/s2-20.2.177}{\emph{JLMS} 1979}); Stadlmann (\href{https://arxiv.org/abs/2212.10867}{arXiv:2212.10867}) & \(\sum_{p_n \le X} (p_{n+1} - p_n)^2\) & Unconditional & \(O_\varepsilon(X^{23/18 + \varepsilon})\); \(O_\varepsilon(X^{1.23 + \varepsilon})\) \\
Carneiro--Milinovich--Soundararajan (\href{https://doi.org/10.4171/CMH/467}{\emph{CMH} 2019}) & Pointwise prime gaps and counts in \((x, x + c\sqrt{x}\log x]\) & RH & Covers \(k \le \lfloor \sqrt{p}/10 \rfloor\) inside \(W_\ell\) on all large \(p\) \\
Guth--Maynard (\href{https://doi.org/10.4007/annals.2026.203.2.6}{\emph{Annals of Mathematics} 203 (2026)}) & Pointwise PNT above \(x^{17/30 + \varepsilon}\) (Cor. 1.3); almost-all PNT above \(X^{2/15 + \varepsilon}\) (Cor. 1.4) & Unconditional & Error \(O_\varepsilon(y \exp(-(\log x)^{1/4}))\) \\
Gafni--Tao (\href{https://doi.org/10.2140/ent.2026.5.221}{\emph{Essential Number Theory} 5 (2026)}) & Exceptional measure \(\mathcal{E}_\delta(X, \theta)\) via zero density \(A(\sigma)\) and zero energy \(A^*(\sigma)\) & Unconditional & Gives \(\mu(1/2) \le 183/260\) (Lemma 1 below) \\
Proposition 1 and Järviniemi's Theorem 1.1 & Prime starts in \((X,2X]\) with \(T(p_i,p_{i+k})>t\) & Unconditional & At most \(k\lceil(\sqrt{2X}-\sqrt X)/(2\sqrt t)\rceil\) for any \(k,t\ge1\). For \(k=1\) the count is \(O_\varepsilon(X^{0.07+\varepsilon}/\sqrt t)\) \\
\textbf{Theorem 1} (this paper) & Untruncated mean \(\mathbb{E}[T(p_i, p_{i + k(p_i)})]\) for \(p_i \in (X, 2X]\) & Unconditional & Full spectrum (1.5)--(1.8) and excess moments for small ranks in (1.5a) \\
\textbf{Theorem 2} (this paper) & Bit-cell prefix miss fraction \(\Pr_\ell(\mathrm{miss})\) and excess \(\mathbb{E}_\ell[U]\) near \(c_* \sqrt{p}\) & Unconditional & Law \(\Phi_{\mathrm{cell}}(\alpha) + O(\ell^{-1})\) and mod-64 shift \(t_\ell(\alpha)\) \\
\textbf{Theorem 3} (this paper) & All starting primes in a moving window, and square tests after a missed prediction & Unconditional & Simultaneous hits for almost all positions when \(\gamma<11173/14012\). The \(r_0\) moment of the maximum additional work is \(O_{\nu,\varepsilon}(X^{-4167/14012+\varepsilon})\) on \((X,2X]\) \\
\end{longtable}\endgroup
}

Multi-gap spans \(p_{i + \nu} - p_i\) are classical in small-gap sieve theory, notably Goldston, Pintz and Yıldırım (\href{https://doi.org/10.7169/facm/1229442618}{\emph{Funct. Approx. Comment. Math.} \textbf{35} (2006), 79--89}) at fixed \(\nu\). Moments of prime counts in intervals starting at primes were studied by Bazzanella, Languasco and Zaccagnini (\href{https://arxiv.org/abs/0809.2967}{arXiv:0809.2967}), and counts of close-prime products \(pq \le x\) with \(q \le r p\) by Saad Eddin and Suzuki (\href{https://arxiv.org/abs/1908.09503}{arXiv:1908.09503}). For a prescribed rank \(k(p)\) we invert the prime count on \((p,q]\) to recover the quadratic Fermat cost (1.1) and use the integer ceiling \(W_\ell=\lceil\ell^2/64\rceil\) to determine the bit-cell transition. For unrestricted ranks, §5.5 counts which pairs under an absolute factor-gap bound can be reached by the candidate centers.

A technical point in the short-interval literature deserves explicit care. To charge exceptional starts in the untruncated mean at rank \(k \asymp \sqrt{p}\), one needs a \textbf{power-saving} bound on the exceptional set of \(\psi(x + h) - \psi(x)\) for lengths \(h = \sqrt{X}(\log X)^{O(1)}\), because Guth and Maynard\textquotesingle s almost-all bound (Corollary 1.4) saves \(\exp(-(\log X)^{1/4})\) in measure, which alone does not dominate a polynomial worst-case Fermat scan \(T = O(X^{2/15 + \varepsilon})\). Bazzanella (\emph{Boll. Unione Mat. Ital.} (8) \textbf{3-B} (2000), 717--726, Lemma 1) also stated exceptional-set bounds for \(\theta \le 1/2\); however, as Gafni and Tao (\href{https://arxiv.org/abs/2505.24017}{arXiv:2505.24017, pp. 5 and 15}) show, those cases are incomplete, and his proof is complete only for \(\theta > 1/2\), where Jutila\textquotesingle s zero-density estimate restricts \(\sigma \le 11/14\). Lemma 1 below evaluates Gafni and Tao\textquotesingle s Theorem 1.3 at \(\theta = 1/2\), giving \(\mu(1/2) \le 183/260\), and records the uniformity in the length that the proofs use.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{3. Power-saving short-interval estimates at the square-root scale}\label{3-power-saving-short-interval-estimates-at-the-square-root-scale}

Write \(\psi(x) = \sum_{n \le x} \Lambda(n)\) for Chebyshev\textquotesingle s prime-power sum. Following Gafni and Tao (\href{https://arxiv.org/abs/2505.24017}{arXiv:2505.24017, Definition 1.1 and Theorem 1.3}), for \(0 < \theta < 1\) and \(\delta > 0\) let

\[\fitmath{\mathcal{E}_\delta(X, \theta)
= \left\{x \in [X, 2X] : \left|\psi(x + x^\theta) - \psi(x) - x^\theta\right| \ge \delta x^\theta\right\},}\]

and let \(\mu(\theta) = \sup_{\delta > 0} \inf\{\xi : |\mathcal{E}_\delta(X, \theta)| \ll_{\delta, \theta} X^\xi\}\). For \(0 \le \sigma < 1\), let \(A(\sigma)\) and \(A^*(\sigma)\) denote the infimal exponents such that the Riemann zeta zero-counting function \(N(\sigma, T)\) and zero-additive-energy count \(N^*(\sigma, T)\) satisfy \(N(\sigma, T) \ll_{\sigma, \varepsilon} T^{A(\sigma)(1 - \sigma) + \varepsilon}\) and \(N^*(\sigma, T) \ll_{\sigma, \varepsilon} T^{A^*(\sigma)(1 - \sigma) + \varepsilon}\) for every \(\varepsilon > 0\).

\textbf{Lemma 1 (Exceptional sets at the square-root scale).} \emph{Put \(t_* = 183/260\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\mu(1/2) \le t_*\).}
\item
  \emph{Fix \(M \ge 0\) and \(\delta > 0\). Uniformly for real \(d\) with \(X^{-1/2}(\log X)^{-M} \le d \le X^{-13/30}(\log X)^{M}\), the measure of \(x \in [X, 2X]\) with \(|\psi((1 + d)x) - \psi(x) - dx| \ge \delta d X\) is \(O_{M, \delta, \varepsilon}(X^{t_* + \varepsilon})\).}
\item
  \emph{Consequently, uniformly for integers \(h \in [X^{1/2}(\log X)^{-M}, X^{17/30}(\log X)^{M}]\), the number of integers \(n \in [X, 2X]\) with \(|\psi(n + h) - \psi(n) - h| \ge \delta h\) is \(O_{M, \delta, \varepsilon}(X^{t_* + \varepsilon})\).}
\end{enumerate}

\emph{Proof.} (1) By Theorem 1.3 of Gafni and Tao (\href{https://arxiv.org/abs/2505.24017}{arXiv:2505.24017, p. 6}) at \(\theta = 1/2\),

\[
\mu(1/2) \le \inf_{\varepsilon_0 > 0} \sup_{\substack{0 \le \sigma < 1 \\ A(\sigma) \ge 2 - \varepsilon_0}} \min\bigl(\mu_{2, \sigma}(1/2), \mu_{4, \sigma}(1/2)\bigr),
\tag{3.1}
\]

where \(\mu_{2, \sigma}(\theta) = (1 - \theta)(1 - \sigma)A(\sigma) + 2\sigma - 1\) and \(\mu_{4, \sigma}(\theta) = (1 - \theta)(1 - \sigma)A^*(\sigma) + 4\sigma - 3\). The bounds of their Table 1 give \(A(\sigma) \le 39/20 < 2\) on \([79/100, 1)\) (the largest value occurs at \(\sigma = 79/100\) on the row \(9/(8(2\sigma - 1))\)), so for \(\varepsilon_0 < 1/20\) the supremum runs over \(\sigma < 79/100\). For \(\sigma \le 1/2\) the trivial bound \((1 - \sigma)A(\sigma) \le 1\) gives \(\mu_{2, \sigma}(1/2) \le 2\sigma - 1/2 \le 1/2\). On \([1/2, 79/100]\) write \(F(\sigma)\) for the bound on \((1 - \sigma)A^*(\sigma)\) from a row of their Table 2 and \(M_F(\sigma) = 4\sigma - 3 + F(\sigma)/2 \ge \mu_{4, \sigma}(1/2)\).

\begin{itemize}
\tightlist
\item
  On \([1/2, 2/3]\), \(F = (10 - 11\sigma)/(2 - \sigma)\) (Heath-Brown). Here \(M_F' = 4 - 6/(2 - \sigma)^2 > 0\), and \(M_F(2/3) = 2/3 < t_*\).
\item
  On \([2/3, 7/10]\), \(F = (18 - 19\sigma)/(4 - 2\sigma)\) (Heath-Brown). Here \(M_F' = 4 - 20/(4 - 2\sigma)^2 > 0\), and \(M_F(7/10) = 183/260 = t_*\).
\item
  Two rows of Tao, Trudgian and Yang on \([7/10, 79/100]\) equal \(H_0 = (90 - 95\sigma)/(6 + 10\sigma)\), and five more satisfy \(F \le H_0\) on their ranges. After cancelling \(18 - 19\sigma > 0\) and clearing positive denominators, these five comparisons reduce to \(\sigma \ge 42/55\), \(19/25\), \(23/30\), \(3/4\) and \(96/125\) respectively, each at or below the left end of its row. Moreover \(2(6 + 10\sigma)(t_* - M_{H_0}(\sigma)) = (10\sigma - 7)(423 - 520\sigma)/65 \ge 0\) on \([7/10, 79/100]\).
\item
  The rows \(2(45 - 44\sigma)/(2\sigma + 15)\) and \((457 - 546\sigma)/(2(61 - 58\sigma))\) give \(M_F' = 4 - 750/(15 + 2\sigma)^2 > 0\) and \(4 - 6800/(122 - 116\sigma)^2 < 0\), respectively. They meet at \(\sigma = 165/226\) with common value \(9845/14012 < t_*\).
\item
  The row \(4(10 - 9\sigma)/(5(4\sigma - 1))\) gives \(M_F' = 4 - 310/(20\sigma - 5)^2 > 0\) up to \(79/100\), with endpoint value \(1877/2700 < t_*\).
\end{itemize}

Thus \(t_*\) bounds the minimum in (3.1). Gafni and Tao plot the bound from their Theorem 1.3 and Tables 1--2 in Figure 4. At \(\theta=1/2\) the calculation above evaluates their tabulated bound exactly, attaining \(t_*=183/260\) at \(\sigma=7/10\). \href{https://arxiv.org/html/2505.24017v1\#S3}{Gafni and Tao, §3 and Figure 4} \texttt{fermat\_unconditional\_bounds.py}

For Lemma 3 we sharpen the fourth-moment bound itself. Theorem 12.8 of Tao, Trudgian and Yang extends the first expression \((10-11\sigma)/(2-\sigma)\) through \(5/7\). Above \(5/7\) it gives \(F=3(25-27\sigma)/(8(2-\sigma))\) through \(315/433\), then \(F=(90-88\sigma)/(15+2\sigma)\) through \(165/226\). On each of these three intervals \(M_F\) increases, with derivative \(4-87/[16(2-\sigma)^2]>0\) on the middle one. Its value at \(165/226\) defines the exponent \(\theta_0:=9845/14012\) of Theorem 3. The next row decreases from this value. All subsequent rows bounded by \(H_0\) lie inside \([73/100,79/100]\), where convexity bounds \(M_{H_0}\) by the larger endpoint value \(\max(1323/1900,9699/13900)<\theta_0\). The last row gives \(1877/2700<\theta_0\). Thus \(4\sigma-3+(1-\sigma)A^*(\sigma)/2\le \theta_0\) throughout \([1/2,79/100]\). \href{https://teorth.github.io/expdb/blueprint.pdf\#page=117}{Tao, Trudgian and Yang, Theorem 12.8}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Gafni and Tao prove Theorem 1.3 by truncating the explicit formula at a height \(T = X^{1 - \theta + o(1)}\) and splitting the zeros \(\rho\) by real part. Zeros near \(\Re \rho = 1\) are removed by the Vinogradov--Korobov zero-free region. Strips on which \(A(\sigma) < 1/(1 - \theta)\) are bounded pointwise by absolute summation. The remaining strips are bounded in mean square or in fourth moment, the latter through \(N^*(\sigma, T)\). Each step uses only the bound \(|a_\rho| \le 2d\) for the coefficient \(a_\rho = ((1 + d)^\rho - 1)/\rho\) of \(x^\rho\) and the size of \(T\), so it applies to any fixed relative length \(d\) with \(T = d^{-1}(\log X)^{O(1)}\). For example, at \(d\asymp X^{-1/2}\log X\) take \(T=\sqrt X(\log X)^8\). The truncation error \(O(X(\log X)^2/T)\) is \(o(\sqrt X/(\log X)^3)\). Testing at this last scale in the second and fourth moments costs only powers of \(\log X\), absorbed by \(X^\varepsilon\). For \(d = X^{\theta - 1 + o(1)}\) with \(1/2 \le \theta \le 17/30\), each fourth-moment strip has exponent \(\mu_{4, \sigma}(\theta) \le \mu_{4, \sigma}(1/2)\). The strips requiring moment bounds also shrink, since \(1/(1 - \theta) \ge 2\). Powers of \(\log X\) in \(d\) change \(T\) by powers of \(\log X\), which are absorbed into \(\varepsilon\).
\item
  It suffices to take \(0<\delta\le1\). Subdivide \([X, 2X]\) into \(O(1/\delta)\) intervals \([X_m, X_{m + 1}]\) of length at most \(\delta X_m / 40\) and put \(d_m = h / X_m\). For \(x \in [X_m, X_{m + 1}]\) the two lengths \(h\) and \(d_m x\) differ by at most \(\delta h / 40\). Enclose the difference of the two windows in an interval of length \(y=\delta h/40\). The primes there contribute at most \((4+o(1))y\) to \(\psi\) by Brun--Titchmarsh, since \(\log y\ge(1/2-o(1))\log X\). For each exponent \(j\ge2\), consecutive \(j\)th powers near \(X\) are spaced by \(\gg\sqrt X\). Their total weight over all exponents is \(O((1+y/\sqrt X)\log^2 X)=o(y)\). Thus the two sums differ by at most \(\delta h/8\) for large \(X\). Moving \(x\) through \([n, n + 1)\) changes \(\psi(x + h) - \psi(x)\) by at most \(2 \log(3X) = o(\delta h)\). Hence each integer \(n \in [X_m, X_{m + 1})\) counted in (3) supplies a unit interval on which \(|\psi((1 + d_m)x) - \psi(x) - d_m x| \ge \delta d_m X_m / 2\), up to \(O(1)\) boundary integers. Since \(h/(2X)\le d_m\le h/X\), part (2) with logarithmic exponent \(M+1\) bounds their measure for each \(m\). \(\square\)
\end{enumerate}

\textbf{Lemma 2 (Uniform prime counts at prime starts).} \emph{Fix \(1/2 \le \beta \le 17/30\), \(B \ge 1\), \(M \ge 0\), and \(0 < \eta < 1/2\). For all sufficiently large \(X\), outside at most \(O_{\beta, B, M, \eta, \varepsilon}(X^{183/260 + \varepsilon})\) prime starts \(p \in (X, 2X]\), every length \(H \in [\eta X^\beta (\log X)^{-M}, B X^\beta (\log X)^{M + 1}]\) satisfies}

\[
(1 - \eta) \frac{H}{\log p} \le \pi(p + H) - \pi(p) \le (1 + \eta) \frac{H}{\log p}.
\tag{3.2}
\]

\emph{Proof.} Put \(H_j = \lfloor \eta X^\beta (\log X)^{-M} (1 + \eta / 8)^j \rfloor\) for \(0 \le j \le J\), where \(J = O_{\beta, M, \eta}(\log \log X)\) is the first index with \(H_J \ge B X^\beta (\log X)^{M + 1}\). Apply Lemma 1(3) with logarithmic exponent \(M+2\) and \(\delta=\eta/8\) to include every \(H_j\), also at \(\beta=1/2\) and \(17/30\). The union of the exceptional integers has size \(O(J X^{183/260 + \varepsilon})\), and \(J\) is absorbed into \(\varepsilon\). Fix a prime start \(p\) outside it. An interval of length at most \(H_J = O(X^{17/30 + o(1)})\) contains \(O(X^{1/15 + o(1)})\) prime squares and \(O(\log X)\) higher prime powers, so prime powers change \(\psi\) by \(o(\eta H_0)\). Since \(\log q = \log p + O(H_J / X)\) throughout \((p, p + H_J]\), it follows that \(\pi(p + H_j) - \pi(p) = (1 \pm \eta / 4) H_j / \log p\) for every \(j\) and large \(X\). The last grid point satisfies (3.2) directly. For \(H_0\le H<H_J\) choose \(j\) with \(H_j \le H < H_{j + 1} \le (1 + \eta / 8) H_j + 2\). Monotonicity of \(\pi\) then gives (3.2). \(\square\)

The geometric grid for the interval lengths costs \(O(\log\log X)\) applications of the estimate.

\textbf{Lemma 3 (Prime counts at variable lengths).} \emph{Use \(L,S\) from Theorem 3, \(\theta_0=9845/14012\) from the proof of Lemma 1, and \(P=\sqrt X\). Outside \(O_{\nu,\varepsilon}(X^{\theta_0+\varepsilon})\) integers \(n\in[X,3X]\),} \[
\sup_{0\le h\le 10PSL}
\left|\pi(n+h)-\pi(n)-\frac{h}{\log n}\right|
\ll_\nu \frac{P}{S^4L}.
\tag{3.3}
\] \emph{For \(PSL^2\le Y\le X^{3/5}\), put} \[
d=Y/(16X),\qquad E_Y=\{x\in[X,3X]:\psi((1+d)x)-\psi(x)<dx/2\}.
\tag{3.4}
\] \emph{Then uniformly in \(Y\),} \[
|E_Y|\ll_{\nu,\varepsilon} X^{\theta_0+\varepsilon}(P/Y)^{37/25}. \tag{3.5}
\]

\emph{Proof.} By the zero-energy estimates in the proof of Lemma 1, including the refinement of Tao, Trudgian and Yang, we may use \(F_{\rm aff}(\sigma)=2(\theta_0+3-4\sigma)\) as an upper bound for \((1-\sigma)A^*(\sigma)\) throughout \(1/2\le\sigma\le79/100\). The original table of Gafni and Tao gives the same inequality with \(t_*=183/260\) in place of \(\theta_0\). \href{https://teorth.github.io/expdb/blueprint.pdf\#page=117}{Tao, Trudgian and Yang, Theorem 12.8}

For \(0<d\le1\), \(T\ge2\) and a strip \(I=[\sigma,\sigma+w]\subset[0,1]\), let \(Z_I(x)\) denote its sum of \(a_\rho x^\rho\) in the explicit formula truncated at height \(T\). The moment bounds in Gafni and Tao\textquotesingle s Lemmas 2.3--2.4, before substitution for \(T\), give \[\fitmath{\frac1X\int_X^{3X}|Z_I(x)|^j\,dx
 \ll d^j X^{j(\sigma+w)}
 \begin{cases}(\log(2T))N(\sigma,T),&j=2,\\ N^*(\sigma,T),&j=4.\end{cases}}\] Indeed \(a_\rho=\int_0^d(1+u)^{\rho-1}du\) has modulus at most \(d\). A fixed smooth majorant in \(\log(x/X)\) bounds the integral by a sum with a rapidly decaying kernel in the ordinate differences. For \(j=2\) each unit interval contains \(O(\log(2T))\) ordinates. For \(j=4\) the convolution bound in Lemma 2.4 leaves \(N^*(\sigma,T)\). The constants are independent of \(d\) and \(T\). At a threshold \(U\), the resulting measure bound contains the factor \((dX/U)^j\). \href{https://arxiv.org/html/2505.24017v1\#S2}{Gafni and Tao, §2, (2.4) and Lemmas 2.3--2.4}

For (3.3), take \(U=P/S^4\) and use relative lengths \(d_j=jU/X\) up to the first above \(10PSL/X\). Truncating the explicit formula at \(PS^4L^4\) leaves error \(O(U/L^2)\). There are \(O(S^5L)=X^{o(1)}\) lengths, and \(d_jX/U\ll S^5L\). At threshold \(U\), a fourth-moment strip of width \(w\) contributes exceptional measure at most \(X^{4\sigma-3+F_{\rm aff}(\sigma)/2+4w+o(1)}=X^{\theta_0+4w+o(1)}\). The second moment at or left of \(1/2\) contributes \(X^{1/2+o(1)}\). With \(w\) sufficiently small, summing over the grid and strips gives \(O_{\nu,\varepsilon}(X^{\theta_0+\varepsilon})\) in total. For the zeros near one use the uniform estimate below. On the remaining strips above \(79/100\), \(A(\sigma)\le39/20\) gives a fixed power saving. Moving a start through a unit interval changes the weighted error at a fixed relative length by \(O(L)\). Removing higher prime powers costs \(O((1+10SL)L^2)\) and replacing the weights of primes by \(\log n\) costs \(O((10PSL)^2/X)\), both \(o(U)\). The first grid length is zero, and the last gives \(d_jn\ge10PSL\) even at \(n=X\). Consecutive actual lengths differ by \(nU/X\le3U\) throughout \([X,3X]\). Monotonicity now gives (3.3) at every length. \href{https://arxiv.org/html/2505.24017v1\#S2}{Gafni and Tao, §2, Lemmas 2.1--2.4}

For clarity, in both truncations used in this lemma the height \(T\) is at most \(X^{1/2+o(1)}\). For \(0<\eta\le\eta_0\) the argument of Gafni and Tao, Lemma 2.1, uses \(N(1-\eta,T)\ll T^{C\eta^{3/2}}\log^{O(1)}T\) with absolute \(C\). Choose \(\eta_0\) so small that \(X^{-\eta}N(1-\eta,T)\ll X^{-\eta/2}L^{O(1)}\). The Vinogradov--Korobov region makes the count zero unless \(\eta\gg L^{-2/3}(\log L)^{-1/3}\). Partial summation over \(\eta\) bounds the absolute contribution on \(\Re\rho\ge1-\eta_0\) by \(O(dX\exp(-c_0(L/\log L)^{1/3}))\) with \(c_0>0\). This is \(o(U)\) on the grid since \(\nu<1/3\), and \(o(Y)\) for (3.5). Only the compact range below \(1-\eta_0\) uses fixed-strip density exponents. \href{https://arxiv.org/pdf/2505.24017\#page=10}{Gafni and Tao, proof of Lemma 2.1}

For (3.5) write \(f=37/25\), \(\lambda=\log Y/L\) and \(V(\lambda)=\theta_0-f(\lambda-1/2)\). The right side is \(X^{V(\lambda)+\varepsilon}\). The choice \(f=2r-1\) at \(r=31/25\) cancels the power of \(Y\) in the restart moment (1.17). As \(Y\) increases, the truncation height \((X/Y)L^4\) decreases. This lets us bound some strips pointwise before taking a fourth moment. On a strip \([\sigma,\sigma+w]\), if \(A(\sigma)\le A_u\) and \((1-\lambda)A_u\le1-\delta\) for fixed \(\delta>0\), absolute summation bounds the zero contribution divided by \(Y\) by \(O_{\sigma,\xi}(X^{-(1-\sigma)\delta+w+\xi})\) for each \(\xi>0\). On compact subintervals of \(\sigma<1\) this is \(o(1)\) for sufficiently small \(w,\xi\). On the remaining strips the fourth-moment exponent for the exceptional measure, up to \(4w+\xi\), is \[\fitmath{E(\lambda,\sigma)=4\sigma-3+(1-\lambda)F(\sigma),}\] where \(F\) bounds \((1-\sigma)A^*(\sigma)\). We may take the smaller of \(F_{\rm aff}\) and the applicable table bound. This choice is independent of \(\lambda\) and gives \(E(1/2,\sigma)\le \theta_0\). The density and energy bounds below are from Tables 1 and 2 of Gafni and Tao. \href{https://msp.org/ent/2026/5-2/ent-v5-n2-p01-s.pdf}{Gafni and Tao, journal Theorem 1.5 and §2} · \href{https://arxiv.org/html/2505.24017v1}{Preprint Theorem 1.3 and tables}

For \(1/2\le\sigma\le37/50\), using \(F_{\rm aff}\) gives \(E(\lambda,\sigma)=\theta_0-(\lambda-1/2)F_{\rm aff}(\sigma)\le V(\lambda)\), since \(F_{\rm aff}(\sigma)\ge f+183/35030\). At or left of \(1/2\) the second-moment exponent \(1-\lambda\) is below \(V(\lambda)\) at both ends of \([1/2,3/5]\) and hence throughout.

For \(37/50\le\sigma\le42/55\) take \(H_0(\sigma)=(90-95\sigma)/(6+10\sigma)\) from Table 2. Write \(A_u(\sigma)=a/(b\sigma+e)\) for the Table 1 bound on each interval in the table below, and set \(\lambda_0=1-1/A_u(\sigma)\). At this length the exponent \(4\sigma-3+(1-\lambda_0)H_0(\sigma)\) is at most \(V(\lambda_0)-m\), where \(m=1/20000\). Indeed, multiplying the difference between \(V(\lambda_0)-m\) and this exponent by \(a(6+10\sigma)\) gives the quadratic \[\fitmath{Q(\sigma)=a(6+10\sigma)(\theta_0-m+3-4\sigma-f/2)
             +(b\sigma+e)\big[f(6+10\sigma)-(90-95\sigma)\big].}\] On each interval \([u,v]\), the minimum of its three Bernstein coefficients \(Q(u)\), \(2Q((u+v)/2)-(Q(u)+Q(v))/2\), and \(Q(v)\) bounds \(Q\) from below.

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
\([u,v]\) & \(A_u(\sigma)\) & Minimum coefficient \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\([37/50,19/25]\) & \(15/(5\sigma+3)\) & \(579003/17515000\) \\
\([19/25,127/167]\) & \(9/(8\sigma-2)\) & \(341977011/61059479375\) \\
\([127/167,42/55]\) & \(15/(13\sigma-3)\) & \(2637243/33909040\) \\
\end{longtable}\endgroup
}

The two rows meeting at \(127/167\) use their respective one-sided bounds. On each row \(1/2<\lambda_0<3/5-10^{-4}\). Increasing \(\lambda_0\) by \(\eta=10^{-4}\) consumes at most \((f-32/25)\eta=1/50000\) of the margin, since \(H_0\) decreases from \(197/134\) to \(32/25\). Taking \(F=\min(F_{\rm aff},H_0)\) and interpolating in \(\lambda\) therefore gives \(E\le V\) throughout \([1/2,\lambda_0+\eta]\). For \(\lambda\ge\lambda_0+\eta\) the bound \((1-\lambda)A_u\le1-\eta A_u\) gives a uniform pointwise saving.

For \(42/55\le\sigma\le47/60\), the Table 1 bound \(15/(13\sigma-3)\) equals \(275/127\) at \(42/55\) and decreases on its row. Each later row in this interval has a smaller upper bound. Thus for \(\lambda\ge7/13\) we have \((1-\lambda)A(\sigma)\le1650/1651<1\). For smaller \(\lambda\), divide the real-part range at \(79/103\) and \(84/109\). On each of the resulting three intervals, the larger of the two constituent Table 2 branches bounds \((1-\sigma)A^*(\sigma)\). Writing \(s=\sigma\) and \(D=18-19s\), the pairs of branches after multiplication by \(1-s\) are, in order, \[\fitmath{\left(\frac{D}{6(15s-11)},\frac{3D}{4(4s-1)}\right),\quad
 \left(\frac{D}{2(37s-27)},\frac{5D}{2(13s-3)}\right),\quad
 \left(\frac{D}{9(3s-2)},\frac{4(10-9s)}{5(4s-1)}\right).}\] Each branch is a decreasing linear fraction with positive increasing denominator on its indicated interval, hence convex. At \(\lambda=7/13\) the resulting upper bound for \(E\) is convex on each interval. Its values at the four endpoints, in order, are \[\fitmath{2307/3575,\qquad 121999/190138,\qquad 15287/24089,\qquad 2009/3120 .}\] All four are less than \(V(7/13)-m\). If \(F_1,F_2\) are the two tabulated branches on one interval, use the same \(F=\min(F_{\rm aff},\max(F_1,F_2))\) at both lengths. Interpolation now gives \(E\le V\) on \([1/2,7/13]\).

For \(47/60\le\sigma\le79/100\) the density bound \(9/[8(2\sigma-1)]\le135/68<2\) suffices at all lengths. The higher strips are covered by the pointwise bounds away from one and the zero-free-region estimate near one used for (3.3). Partition the strips at the stated real-part endpoints, then take \(w,\xi\) small enough for the pointwise margins and the given \(\varepsilon\). There are finitely many strips independent of \(Y\), and the truncation error is \(o(Y)\) throughout. This proves (3.5). \(\square\)

\protect\phantomsection\label{restart-moment-endpoint}{}

\textbf{Endpoint of the strip comparison.} Let \(\sigma_0=127/167\) and approach it from the left on the density row \(A_u=9/(8\sigma-2)\). At \(\lambda_0=1-1/A_u\) the pointwise test reaches equality. In the limit \(\lambda_0\to\lambda_c=821/1503\) and \(H_0(\sigma_0)=2965/2272<F_{\rm aff}(\sigma_0)\). The second-moment bound \(2\sigma-1+(1-\lambda_0)(1-\sigma)A_u=\sigma\) is larger than the fourth-moment bound at the limit. Consequently, at lengths just below \(\lambda_0\) the tabulated comparisons require \[\fitmath{f\le f_0=\frac{\theta_0-4\sigma_0+3-(1-\lambda_c)H_0(\sigma_0)}{\lambda_c-1/2}
   =\frac{409894541}{276568856},\qquad r_0=(1+f_0)/2 .}\] The smaller density bound on the next row first applies at \(\sigma_0\).

To attain this value in (3.5), substitute \(f=f_0\) and \(m=0\) in \(Q\). On the first and third rows all three Bernstein coefficients exceed \(1/50\). On the middle row the first two exceed \(1/200\) and the third is zero. Also \(F_{\rm aff}(37/50)>f_0\), and at \(7/13\) each of the four displayed endpoint values lies more than \(1/4000\) below \(\theta_0-f_0(7/13-1/2)\). The second-moment comparison \(1-\lambda<\theta_0-f_0(\lambda-1/2)\) still holds at \(1/2\) and \(3/5\). \texttt{fermat\_unconditional\_bounds.py}

For any \(37/25\le f<f_0\), replacing \(f_0\) by \(f\) adds \((f_0-f)(\lambda_0-1/2)\) to the exponent margin at every switch \(\lambda_0(\sigma)\) on the three rows. The gain is uniformly positive for fixed \(f<f_0\) because \(\inf(\lambda_0-1/2)>0\) on their union. Choose a fixed positive overshoot smaller than the margin divided by \(1+f_0\), then interpolate and apply the pointwise test as in Lemma 3. Thus (3.5) holds at each such \(f\). Given \(\varepsilon>0\), choose \(f_0-f<5\varepsilon\) and use exponent loss \(\varepsilon/2\) there. Since \(Y/P\le X^{1/10}\), the factor \((Y/P)^{f_0-f}\) costs at most \(X^{\varepsilon/2}\). This proves (3.5) with exponent \(f_0\) and the same uniformity in \(Y\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{4. Proof of Theorem 1}\label{4-proof-of-theorem-1}

Let \(\mathcal{P}(X) = \{p_i : X < p_i \le 2X\}\), so \(|\mathcal{P}(X)| = \pi(2X) - \pi(X) = (1 + o(1)) X / \log X\) by the prime number theorem.

\textbf{Part 1: Bounded and small ranks.} Assume \(1 \le k(p_i) \le K(X)\) with \(K(X) \le X^{1/3}\). Because \(T(p_i, p_{i + k}) = 1\) whenever \(\Delta_k(p_i) < 4\sqrt{p_i} + 4\), and \(1 + \lfloor (\sqrt{q} - \sqrt{p})^2 / 4 \rfloor \le 1 + \Delta_k(p_i)^2 / (16 p_i)\) for every \(q > p_i\), any start with \(T(p_i, p_{i + k}) > 1\) has \(T(p_i, p_{i + k}) - 1 \le \Delta_k(p_i)^2 / (16 X)\). By Cauchy--Schwarz on (1.3),

\[
\Delta_k(p_i)^2 = \left(\sum_{j = 0}^{k(p_i) - 1} g_{i + j}\right)^2 \le K(X) \sum_{j = 0}^{K(X) - 1} g_{i + j}^2.
\tag{4.1}
\]

By Corollary 1.3 of Guth and Maynard (\href{https://arxiv.org/abs/2405.20552}{arXiv:2405.20552, p. 2}), for large \(X\) the interval \((2X, 2X + (2X)^{3/5}]\) contains \((1 + o(1))(2X)^{3/5} / \log X > X^{1/3} \ge K(X)\) primes, so every gap \(g_{i + j}\) in (4.1) has \(p_{i + j} \le 3X\). Summing (4.1) over all \(p_i \in \mathcal{P}(X)\) counts each squared gap \(g_n^2\) with \(p_n \le 3X\) at most \(K(X)\) times:

\[
\sum_{p_i \in \mathcal{P}(X)} \bigl(T(p_i, p_{i + k(p_i)}) - 1\bigr)
\le \frac{K(X)^2}{16 X} \sum_{p_n \le 3X} g_n^2.
\tag{4.2}
\]

Heath-Brown (\href{https://doi.org/10.1112/jlms/s2-20.2.177}{\emph{JLMS} (2) \textbf{20} (1979), 177--178}) proved \(\sum_{p_n \le 3X} g_n^2 \ll_\varepsilon X^{23/18 + \varepsilon}\) unconditionally. Dividing (4.2) by \(|\mathcal{P}(X)| \asymp X / \log X\) and absorbing \(\log X\) into \(X^\varepsilon\) yields \(\mathbb{E}[T(p, q)] = 1 + O_\varepsilon(K(X)^2 X^{23/18 - 2 + \varepsilon}) = 1 + O_\varepsilon(K(X)^2 X^{-13/18 + \varepsilon})\). Substituting Stadlmann\textquotesingle s bound \(\sum_{p_n \le 3X} g_n^2 \ll_\varepsilon X^{1.23 + \varepsilon}\) (\href{https://arxiv.org/html/2212.10867v2\#S1}{Stadlmann, Theorem 1}) gives \(1 + O_\varepsilon(K(X)^2 X^{-0.77 + \varepsilon})\).

\protect\phantomsection\label{linear-rank-work}{}

\textbf{Ranks below the first step.} To obtain (1.5) we count the starts with long spans directly. We now assume only \(k(p)\le\min(K,(4-\kappa)\sqrt p/\log p)\), allowing \(K>X^{1/3}\). Set \(P=\sqrt X\), \(L=\log X\) and \(\theta_0=9845/14012\). Replace \(K\) by \(\min(\lfloor K\rfloor,\lceil6P/L\rceil)\), which still bounds all allowed ranks. If \(T>1\), then \(\Delta=q-p\ge4\sqrt p+4\). Each integer \(x\in[p,p+\kappa P/8]\) has \((x,x+(4-\kappa/2)\sqrt p]\subset(p,q)\). This interval contains fewer than \(k(p)\) primes. Its expected count at \(x\) exceeds \(k(p)\) by \(\gg_\kappa P/L\). For \(S=\exp(L^{1/4})\) its length lies in (3.3), whose tolerated error is \(o(P/L)\). Each such start supplies \(\gg_\kappa P\) exceptional integers. At each integer the overlap is at most \(K\), since all covering starting primes after the earliest lie before its \(k(p)\)-th successor. Hence at most \(O_{\kappa,\varepsilon}(K X^{\theta_0-1/2+\varepsilon})\) starts have \(T>1\).

On spans \(\Delta\le PSL^2\) the excess raised to the fixed power \(r_0\) is \(O((1+S^2L^4)^{r_0})=X^{o(1)}\). For larger spans use dyadic bins \(y<\Delta\le2y\), starting at \(PSL^2\). The pointwise short-interval prime number theorem supplies more than \(K\) primes in every following interval of length \(X^{3/5}\). Since \(KL=o(y)\), the overlap argument (5.5) applies with this \(K\), by enlarging each rank to \(K\). With \(f_0=2r_0-1\) in (3.5), the total \(r_0\)th power of the excess in one bin is \[\fitmath{\ll_\varepsilon
 \left(\frac yP\right)^{2r_0}\frac K y X^{\theta_0+\varepsilon}
 \left(\frac P y\right)^{f_0}
 =\frac K P X^{\theta_0+\varepsilon}.}\] The same bound holds for the short spans by the preceding count. Sum the bins and divide by \(|\mathcal P(X)|\sim X/L\), absorbing logarithms into \(\varepsilon\). The exponent is \(\theta_0-3/2=-11173/14012\). Since the excess is a nonnegative integer, every power between \(1\) and \(r_0\) is bounded by its \(r_0\)th power.

Under RH there is a shorter calculation with fixed lengths. Partition the prime starts into \(O_\kappa(1)\) ranges \([U,(1+e)U]\), with \(e>0\) sufficiently small that \((4-\kappa)\sqrt{1+e}<4-3\kappa/4\). For spans with \(T>1\) use the preceding overlap intervals with fixed test length \((4-\kappa/2)\sqrt U\). The deficit in \(\psi\) is \(\gg_\kappa P\), since the primes carry at most \(k(p)\log(3X)\) and higher prime powers contribute \(O(L^2)\) at this length. The fixed-length Selberg mean square bounds the measure of deficient starts by \(O_\kappa(XL^2/P)\). The overlap count is therefore \(O_\kappa(KXL^2/P^2)\), which suffices for the spans \(\Delta\le64P\) of bounded cost. For larger bins use the fixed length \(y/2\) from starts \(x\in[p,p+y/2]\). Here \(KL\le(6+o(1))P\), and prime powers contribute \(O((1+y/P)L^2)=o(y)\), so the deficit is \(\gg y\). The same bound gives \(O(KXL^2/y^2)\) prime starts, of cost \(O(y^2/X)\) each. The pointwise RH estimate \(\psi(v)=v+O(\sqrt v\log^2 v)\) supplies every allowed rank within \(O(P L^2)\), taking the implied length constant sufficiently large. Thus there are \(O(\log L)\) bins. Division by \(|\mathcal P(X)|\) gives \(O_\kappa(K X^{-1}L^3\log L)\) for the mean excess. \hyperref[single-center-rh-proof]{Fixed-length RH estimate}

\textbf{Uniform worst-case bound on every prime start.} Before treating growing ranks, fix \(0 < \varepsilon_1 < 1/100\). Whenever \(k(p) \le p^{17/30 + \varepsilon_1 / 2}\) for large \(X\), Guth and Maynard\textquotesingle s Corollary 1.3 applied at \(y = p^{17/30 + \varepsilon_1}\) gives \(\pi(p + y) - \pi(p) = (1 + o(1)) p^{17/30 + \varepsilon_1} / \log p > k(p)\) for \textbf{every} \(p \in \mathcal{P}(X)\). Hence \(\Delta_{k(p)}(p) \le p^{17/30 + \varepsilon_1}\) and

\[
T(p, q) \le 1 + \frac{\Delta_{k(p)}(p)^2}{16 p} \ll_{\varepsilon_1} X^{2/15 + 2\varepsilon_1}
\tag{4.3}
\]

uniformly on all of \(\mathcal{P}(X)\).

\textbf{Small ranks and higher moments.} Assume \(1\le k(p)\le K\le X^{1/20}\). We prove (1.5a) by charging the length of each span to its large constituent gaps. By (4.3) all spans lie in \((X,4X]\) for sufficiently large \(X\) and have length \(\Delta\ll X^{17/30+\varepsilon_1}\). Every elementary gap belongs to at most \(K\) spans, even for a varying rank rule, since its starting index permits at most \(K\) starting indices of the span.

Only \(T>1\) contributes, so \(\Delta\ge4\sqrt X\). If \(\Delta<4K\sqrt X\), gaps shorter than \(2X^{9/20}\) have total length at most \(2KX^{9/20}\le2\sqrt X\le\Delta/2\). If \(\Delta\ge4K\sqrt X\), gaps shorter than \(2\sqrt X\) have total length at most \(2K\sqrt X\le\Delta/2\). In either range the span is at most twice the sum of the remaining gaps. The two thresholds dominate respectively \(x^{9/20}\) and \(x^{1/2}\) for both \(x=X\) and \(x=2X\). Järviniemi\textquotesingle s Theorems 1.2 and 1.1, applied to these two dyadic blocks, therefore give \[\fitmath{\sum_{\substack{T>1\\ \Delta<4K\sqrt X}}\Delta\ll_\varepsilon K X^{63/100+\varepsilon},
 \qquad
 \sum_{\Delta\ge4K\sqrt X}\Delta\ll_\varepsilon K X^{57/100+\varepsilon}.}\] This also pays for spans crossing \(2X\). In each sum use \((T-1)^r\le\Delta^{2r}/(16X)^r\) and bound the factor \(\Delta^{2r-1}\) by \(4K\sqrt X\) or \(O(X^{17/30+\varepsilon_1})\), respectively, raised to that same power. After division by \(|\mathcal P(X)|\), the powers of \(X\) are \[\fitmath{\frac{63}{100}+\frac{2r-1}{2}-r-1=-\frac{87}{100},\qquad
 \frac{57}{100}+\frac{17(2r-1)}{30}-r-1
 =-\frac{93}{100}+\frac{2r-1}{15},}\] up to arbitrarily small losses, choosing \(\varepsilon_1\) in terms of \(r,\varepsilon\). This proves (1.5a). Its second exponent at \(r=1\) is \(-259/300\). Both exponents, including the factors of \(K\), are negative in the stated open moment ranges. \href{https://arxiv.org/pdf/2212.10965\#page=2}{Järviniemi, Theorems 1.1 and 1.2}

\textbf{Part 2. Discrete step-ladder ranks.} Fix \(c>0\) and \(k(p)=\lfloor c\sqrt p/\log p\rfloor\). Write \(\theta_0=9845/14012\). Except at \(O_{c,\varepsilon}(X^{\theta_0+\varepsilon})\) starts, the simultaneous successor estimate of §5.4 gives \(q-p=k(p)\log p+O(\sqrt X\exp(-3(\log X)^{1/4}))=c\sqrt p+o(\sqrt p)\) uniformly. Consequently \((\sqrt q-\sqrt p)^2/4=c^2/16+o(1)\) there. If \(c^2/16\) is nonintegral its floor is eventually constant. If \(c^2/16=m\) is integral, \(T\) is either \(m\) or \(m+1\) on these starts.

On any set of at most \(X^{\theta_0+o(1)}\) exceptional starts at these ranks, summing by span length as in (5.5) below with \(2r_0-1=f_0\) gives \(\sum T^{r_0}\ll_\varepsilon X^{\theta_0+\varepsilon}\). Since \(T\ge1\) and there are \(\asymp X/\log X\) starting primes, the exceptional contribution to the mean is \(O_{c,\varepsilon}(X^{-4167/14012+\varepsilon})\). This proves (1.6) and the boundary sandwich. For ranks bounded by \(\lfloor(4-\kappa)\sqrt p/\log p\rfloor\), use monotonicity in the rank and apply (1.6) to \(c=4-\kappa\).

\textbf{Part 3: Logarithmic and power-rank continuum.} First let \(k(p) = \lfloor c \sqrt{p} (\log p)^{-\gamma} \rfloor\) with fixed \(c > 0\) and \(\gamma < 1\). Partition \(\mathcal{P}(X)\) into three sets:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Extreme exceptions \(\mathcal{E}_{\mathrm{ext}}\):} primes failing Lemma 2 at \(\beta = 1/2\), \(M = |\gamma| + 1\), \(B = 2c + 1\), and \(\eta = 1/4\). By Lemma 2 and (4.3), \(|\mathcal{E}_{\mathrm{ext}}| / |\mathcal{P}(X)| \ll_{c, \gamma, \varepsilon_1} X^{-77/260 + 2\varepsilon_1}\) and these starts contribute \(O_{c, \gamma, \varepsilon}(X^{-127/780 + \varepsilon})\) to \(\mathbb{E}[T]\). Every \(p \notin \mathcal{E}_{\mathrm{ext}}\) satisfies \(q - p \le 2c \sqrt{p} (\log p)^{1 - \gamma}\) and hence \(T(p, q) \ll_{c, \gamma} (\log X)^{2 - 2\gamma} + 1\).
\item
  \textbf{Moderate exceptions \(\mathcal{E}_{\mathrm{mod}}\):} primes in \(\mathcal{P}(X) \setminus \mathcal{E}_{\mathrm{ext}}\) failing Guth and Maynard\textquotesingle s almost-all short-interval estimate (Corollary 1.4 of \href{https://arxiv.org/abs/2405.20552}{arXiv:2405.20552, p. 3}) on a uniform length grid of spacing \(s = \lfloor \sqrt{X} (\log X)^{-D - 2} \rfloor\) covering \([0, (2c + 1)\sqrt{2X}(\log 2X)^{1 - \gamma}]\), where \(D = 2|\gamma| + 5\). There are \(O_{c, \gamma}((\log X)^{D + 4 - \gamma})\) grid lengths; the non-empty ones above \(X^{2/5}\) fall inside \([X^{2/15 + 1/10}, X^{0.99}]\), so Corollary 1.4 bounds the union of exceptional integers in \([X, 2X]\) by \(O_{c, \gamma}(X (\log X)^{D + 4 - \gamma} \exp(-(\log X)^{1/4}))\), a prime fraction \(O_{c, \gamma}((\log X)^{-D})\). Multiplying by \(T(p, q) \ll_{c, \gamma} (\log X)^{2 - 2\gamma} + 1\) bounds the contribution of \(\mathcal{E}_{\mathrm{mod}}\) to \(\mathbb{E}[T]\) by \(O_{c, \gamma}((\log X)^{-3})\).
\item
  \textbf{Typical starts \(\mathcal{P}(X) \setminus (\mathcal{E}_{\mathrm{ext}} \cup \mathcal{E}_{\mathrm{mod}})\):} interpolating \(\pi(p + y) - \pi(p)\) between adjacent grid points gives \(\pi(p + y) - \pi(p) = y / \log p + O_{c, \gamma}(\sqrt{X} (\log X)^{-D - 1})\) simultaneously across the band around \(k(p) \log p\). Bracketing \(k(p)\) at \(y_\pm = k(p)\log p \pm \sqrt{X} (\log X)^{-D / 2}\) yields \(q - p = c \sqrt{p} (\log p)^{1 - \gamma} + O_{c, \gamma}(\sqrt{X} (\log X)^{1 - D / 2} + \log X)\). Substituting into (1.1) gives \[\fitmath{T(p, q) = \frac{c^2}{16} (\log p)^{2 - 2\gamma} + O_{c, \gamma}\!\left((\log X)^{-1} + 1\right).}\]
\end{enumerate}

On \((X, 2X]\), \((\log p)^{2 - 2\gamma} = (\log X)^{2 - 2\gamma} + O_\gamma((\log X)^{1 - 2\gamma})\), so averaging over \(\mathcal{P}(X)\) proves (1.7).

Now let \(k(p) = \lfloor c p^\beta \rfloor\) with fixed \(c > 0\) and \(1/2 \le \beta < 1\). The case \(\beta = 1/2\) is \(\gamma = 0\) of (1.7). For \(1/2 < \beta \le 17/30\), apply the exact same three-way decomposition at scale \(p^\beta \log p\): Lemma 2 at this \(\beta\) combined with (4.3) bounds the extreme-exception contribution by \(O_{c, \varepsilon}(X^{-127/780 + \varepsilon})\), Corollary 1.4 on a grid of spacing \(\lfloor X^\beta (\log X)^{-6} \rfloor\) bounds the moderate-exception contribution by \(O_{c, \beta}(X^{2\beta - 1} (\log X)^{-2})\), and on typical starts \(q - p = c p^\beta \log p \bigl(1 + O_{c, \beta}((\log X)^{-3})\bigr)\). Since \(q - p = o(p)\) for every fixed \(\beta < 1\), \((\sqrt{q} + \sqrt{p})^2 = 4p\bigl(1 + O(p^{\beta - 1} \log p)\bigr)\), giving

\[
T(p, q) = \frac{c^2}{16} p^{2\beta - 1} (\log p)^2 \left(1 + O_{c, \beta}\!\left((\log X)^{-3}\right)\right) + O(1)
\tag{4.4}
\]

on all typical starts. If \(17/30<\beta\le9/10\), Guth and Maynard\textquotesingle s pointwise Corollary 1.3 applies directly to \(y_\pm=k(p)\log p(1\pm(\log X)^{-3})\). If \(9/10<\beta<1\), divide each interval into \(\lceil y_\pm/p^{3/4}\rceil\) intervals of equal length \(\asymp p^{3/4}\) and apply the same corollary on each. The comparison with the logarithmic integral in both cases follows from \(1/\log u=(1/\log p)(1+O(y_\pm/(p\log p)))\) for \(p\le u\le p+y_\pm\). Since \(y_\pm/p\ll_c X^{\beta-1}\log X\), the relative error in the count is \(O_{c,\beta}(X^{\beta-1}+(\log X)\exp(-c_1(\log X)^{1/4}))=o((\log X)^{-3})\) for some \(c_1>0\). Uniformly for \(p\in\mathcal P(X)\), \[\fitmath{\pi(p+y_-)-\pi(p)<k(p)<\pi(p+y_+)-\pi(p),}\] since the main terms are \(k(p)(1\pm(\log X)^{-3})\). This brackets the successor and proves (4.4) pointwise for \(\beta>17/30\).

Finally, summing \(p^{2\beta - 1} (\log p)^2\) over \(p \in \mathcal{P}(X)\) by partial summation against \(\pi(t) = \operatorname{li}(t) + O(t (\log t)^{-3})\) gives

\[\fitmath{\frac{1}{|\mathcal{P}(X)|} \sum_{p \in \mathcal{P}(X)} p^{2\beta - 1} (\log p)^2
= \frac{\log X}{X} \int_X^{2X} t^{2\beta - 1} \log t\,dt \left(1 + O_\beta\!\left(\frac{1}{\log X}\right)\right)
= \left(\frac{2^{2\beta} - 1}{2\beta} + O_\beta\!\left(\frac{1}{\log X}\right)\right) X^{2\beta - 1} (\log X)^2,}\]

which combines with (4.4) to establish (1.8). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{5. The bit-cell transition and the predicted midpoint}\label{5-the-bit-cell-transition-and-the-predicted-midpoint}

\subsubsection*{5.1. Proof of Theorem 2}\label{51-proof-of-theorem-2}

\textbf{Exact integer endpoint in a bit cell.} Fix \(\ell \ge 4\) and odd primes \(2 < p < q\) with \(2^{\ell - 1} \le N = pq < 2^\ell\). Because \(a = (p + q) / 2\) has the required parity and \(\sqrt{N}\) is non-integral, the prefix \([\lceil \sqrt{N} \rceil, \lceil \sqrt{N} \rceil + W_\ell]\) contains \(a\) if and only if \(a \le \lfloor \sqrt{N} \rfloor + 1 + W_\ell\), which for integer \(a\) and irrational \(\sqrt{N}\) is equivalent to \(a - \sqrt{N} < W_\ell + 1 = u_\ell\). Rewriting \(a - \sqrt{pq} < u_\ell\) as \((\sqrt{q} - \sqrt{p})^2 < 2u_\ell\), i.e., \(q - p - 2u_\ell < \sqrt{8 u_\ell p}\), an integer \(q > p\) satisfies this strict inequality if and only if either \(q \le p + 2u_\ell\) or \((q - p - 2u_\ell)^2 \le 8 u_\ell p - 1\), which is \(q \le p + 2u_\ell + \lfloor \sqrt{8 u_\ell p - 1} \rfloor = Q_\ell(p)\). This proves (1.11); in ordinal terms, \(p_i p_{i + k} \in [2^{\ell - 1}, 2^\ell)\) is factored by the prefix if and only if

\[
C_\ell(p_i) := \pi(Q_\ell(p_i)) - \pi(p_i) \ge k.
\tag{5.1}
\]

For example, take \(p=11\) and a nine-bit product. Then \(W_9=2\) and \(Q_9(11)=33\). The sixth prime after \(11\) is \(31\). For \(N=341\) the scan ends at \(21\), exactly the midpoint. The seventh prime is \(37\). The product \(407\) still has nine bits. The scan ends at \(23\), while the factor midpoint is \(24\). Thus the prime count in \((11,33]\) gives the last successful rank for this starting prime and bit length.

\textbf{Part 1. Unordered prime-pair coverage.} For \(X<p<q\le2X\), the bit length \(\ell=\lfloor\log_2(pq)\rfloor+1\) equals \(2\log_2 X+O(1)\). Uniformly for all such pairs, \(u_\ell=(\log p)^2/(16(\log2)^2)+O(\log X)\) and \(Q_\ell(p)-p=c_*\sqrt p\log p+O(\sqrt X)\). Fix \(0<\eta<c_*/2\). For large \(X\) the partner cutoffs at \(p+(c_*\pm\eta)\sqrt p\log p\) enclose the actual cutoff for every possible product bit length. Apply Lemma 2 to these two lengths with relative tolerance \(\eta/(1+c_*)\). Except for \(O_{\eta,\varepsilon}(X^{183/260+\varepsilon})\) starts and the final \(O(\sqrt X\log X)\) integers near \(2X\), the count of partners factored by the prefix is \((c_*+O(\eta))\sqrt p\). The excluded starts supply \(O_{\eta,\varepsilon}(X^{183/260+1/2+\varepsilon}+X(\log X)^2)=o(X^{3/2}/\log X)\) pairs, since each partner must lie within \(O(\sqrt X\log X)\) of its start. Partial summation gives \(\sum_{X<p\le2X}\sqrt p\sim\tfrac23(2^{3/2}-1)X^{3/2}/\log X\). Divide by \(\binom{\pi(2X)-\pi(X)}{2}\sim X^2/(2(\log X)^2)\) and let \(\eta\downarrow0\) to obtain (1.12).

\textbf{Part 2: Scaling window and mod-64 shift.} Set \(Z = 2^{\ell / 2}\) and fix \(0 \le \alpha \le 1\) with \(k_\ell(p) = \lfloor c_*(1 + \alpha / \ell)\sqrt{p} \rfloor\). By the prime-span bound used in (4.3) at \(\varepsilon_1=1/120\), every prime \(p_i\) in this range satisfies \(p_{i + k_\ell(p_i)} - p_i \le p_i^{7/12}\) for large \(\ell\). Consequently, the exact bit-cell cohort \(\mathcal{S}_\ell(\alpha) = \{p_i > 2 : 2^{\ell - 1} \le p_i p_{i + k_\ell(p_i)} < 2^\ell\}\) differs from the reference prime interval \(\mathcal{I}_\ell = \{p \text{ prime} : Z / \sqrt{2} \le p < Z\}\) on at most \(O(Z^{7/12})\) integers near the two endpoints, a proportion \(O(Z^{-5/12} \log Z)\) of starts. In particular, by the prime number theorem its cardinality is \((1-1/\sqrt{2}+o(1))Z/\log Z\), uniformly for \(0\le\alpha\le1\). For a fixed nominal coefficient \(c>0\) the same comparison applies because \(k(p)=O_c(\sqrt p)\) and \(k(p)\ge1\) eventually.

Write \(h_\ell(p) = Q_\ell(p) - p \asymp \sqrt{Z} \log Z\) on \(\mathcal{I}_\ell\). Fix \(D > 0\) and place a uniform grid of spacing \(\lfloor \sqrt{Z} (\log Z)^{-D - 1} \rfloor\) over \([\sqrt Z\log Z/3,\,3\sqrt Z\log Z]\), extending each end by one grid step. This range contains both \(h_\ell(p)\) and the lengths \(k_\ell(p)\log p\pm\sqrt Z\,\ell^{-3}\) used below. There are \(O_D((\log Z)^{D + 2})\) grid lengths, each lying in \([(Z / 2)^{2/15+1/10},(Z / 2)^{0.99}]\) for large \(\ell\). Applying Guth and Maynard\textquotesingle s Corollary 1.4 on \([Z / 2, Z]\), taking the union over the grid, and bracketing each prime count between its two adjacent grid lengths yields

\[
\pi(p+h)-\pi(p) = \frac{h}{\log p} + O_D\!\left(\frac{\sqrt{Z}}{(\log Z)^D}\right)
\tag{5.2}
\]

for every \(h\in[\sqrt Z\log Z/3,3\sqrt Z\log Z]\) on the same set of primes \(p\in\mathcal I_\ell\). The excluded fraction is \(O_D(\ell^{-D})\). In particular \(h=h_\ell(p)\) gives the estimate for \(C_\ell(p)\).

Parameterize \(p \in \mathcal{I}_\ell\) by \(\tau = \ell - 2 \log_2 p \in (0, 1]\), so \(\log p = \frac{\ell - \tau}{2} \log 2\). Using \(u_\ell = \frac{\ell^2}{64}(1 + 64 d_\ell / \ell^2)\) and \(\sqrt{8 u_\ell p - 1} = \frac{\ell}{2\sqrt{2}}\sqrt{p}\sqrt{1 + 64 d_\ell / \ell^2} + O(\ell^{-1} p^{-1/2})\), (1.11) gives

\[
\frac{h_\ell(p)}{\sqrt{p} \log p}
= c_* \frac{\ell}{\ell - \tau} \sqrt{1 + \frac{64 d_\ell}{\ell^2}} + O\!\left(\frac{\ell}{\sqrt{p}}\right).
\tag{5.3}
\]

As \(\tau\) increases across \((0, 1]\), the smooth leading term \(g_\ell(\tau) := c_* \frac{\ell}{\ell - \tau}\sqrt{1 + 64 d_\ell / \ell^2}\) strictly increases with derivative \(g_\ell'(\tau) \asymp 1 / \ell\). Solving \(g_\ell(\tau) = c_*(1 + \alpha / \ell)\) gives \(\tau = t_\ell(\alpha)\) as defined in (1.13), and expanding \(\sqrt{1 + 64 d_\ell / \ell^2} = 1 + 32 d_\ell / \ell^2 + O(\ell^{-4})\) with \(32 d_\ell = 32 + r(\ell) / 2\) yields \(t_\ell(\alpha) = \alpha - (\alpha^2 + 32 + r(\ell)/2) / \ell + O(\ell^{-2})\).

\begin{itemize}
\tightlist
\item
  At \(\alpha=0\), success of the single rounded prediction implies \(a-\sqrt N\le(\log_2 N)^2/64+1<W_\ell+1\), which puts \(a\) within the prefix. The same inclusion holds for fixed \(0<c<c_*\) since \(c^2(\log N)^2/32\le(\log_2 N)^2/64\). For fixed \(c>c_*\), the good starts of §5.4 have \(a-\sqrt N-W_\ell=(c^2-c_*^2)(\log p)^2/8+O_c(\log p)>1\) for large \(\ell\). In each case the opposite outcome is confined to \(O_{c,\varepsilon}(Z^{9845/14012+\varepsilon})\) starts. The exact cohort has \(\asymp Z/\log Z\) primes, giving the stated bit exponent.
\item
  For \(A>0\), the grid and exceptional set in (5.2) are common to all \(0\le\alpha\le1\). The rank floor changes the normalized count by at most \(1/\sqrt p\), and the derivative in \(\tau\) of the leading term in (5.3) is \(\asymp1/\ell\) throughout the cell. Choose \(D=A+4\) in (5.2). Off the exceptional set the miss indicator agrees with \(1_{\{\tau<v_\ell(\alpha)\}}\) except within \(O_A(\ell^{1-D})\) of \(t_\ell(\alpha)\). This strip contains \(O_A(1+Z\ell^{1-D})\) integers. Write \(M(v)=\operatorname{li}(Z)-\operatorname{li}(Z2^{-v/2})\). The prime number theorem with logarithmic remainder gives \(M(v)+O_B(Z\ell^{-B})\) primes in \([Z2^{-v/2},Z)\), uniformly for \(0\le v\le1\) and every fixed \(B>0\), by subtracting its values at the two endpoints. The actual cohort therefore has size \(M(1)+O_B(Z\ell^{-B}+Z^{7/12})\). Since \(M(1)\asymp Z/\ell\), taking \(B=A+4\) gives the first equality in (1.14). Throughout this cell \(\log p=\log Z+O(1)\). Evaluating the ratio of the two integrals and using \(v_\ell(\alpha)=\alpha+O(\ell^{-1})\) gives the second equality.
\end{itemize}

For the moving coefficient, let \(y=32d_\ell/\ell^2\). The identity \[\fitmath{1-\frac{\sqrt{1+2y}}{1+y}=\frac{y^2}{(1+y)(1+y+\sqrt{1+2y})}}\] gives \(v_\ell(\alpha_\ell)=512d_\ell^2/\ell^3+O(\ell^{-5})\). With \(b=(\log2)/2\), substitution gives \(M(v)=Z\int_0^v e^{-bu}/(\ell-u)\,du\). Thus \(M'(0)/M(1)=b/(1-2^{-1/2})+O(\ell^{-1})\) and \(M''(v)/M(1)=O(1)\) on the cell. Taylor\textquotesingle s formula in (1.14) proves the corollary. At the exact square-root coefficient \(t_\ell=0\).

\textbf{Part 3: Expected post-window excess.} Apply the grid estimate (5.2) with \(D > 5\) around \(k_\ell(p) \log p \pm \sqrt{Z} \ell^{-3}\) to obtain \(q - p = k_\ell(p)\log p + O(\sqrt{Z} \ell^{-3})\) outside a proportion \(O_D(\ell^{-D})\) of starts. Substituting into \(a - \sqrt{N} = (q - p)^2 / (2(\sqrt{p} + \sqrt{q})^2)\) on \(\mathcal{I}_\ell\) gives

\[\fitmath{a - \sqrt{N} = \frac{(\ell - \tau)^2}{64} \left(1 + \frac{\alpha}{\ell}\right)^2 + O(1)
= \frac{\ell^2}{64} + \frac{\ell(\alpha - \tau)}{32} + O(1).}\]

Since \(W_\ell = \ell^2 / 64 + O(1)\) and every two integer steps above \(\lceil \sqrt{N} \rceil + W_\ell\) add one parity-compatible center, \(U(p, q) = \frac{\ell}{64} \max(0, \alpha - \tau) + O(1)\) on good starts. Integrating \(\max(0, \alpha - \tau)\) against the cumulative distribution \(F_\ell(s) = \Phi_{\mathrm{cell}}(s) + O(\ell^{-1})\) of \(\tau\) gives \(\frac{\ell}{64} \int_0^\alpha \Phi_{\mathrm{cell}}(s)\,ds + O(1)\). To control the remaining starts in the expectation, apply Lemma 2 at \(X = Z / 2\) with upper rank bound \(2\sqrt{p}\): starts outside Lemma 2 have fraction \(O_\varepsilon(Z^{-77/260 + \varepsilon})\) and uniform cost \(U \le T \ll_\varepsilon Z^{2/15 + \varepsilon}\) by (4.3), contributing \(O_\varepsilon(Z^{-127/780 + 2\varepsilon})\), while moderate exceptions outside (5.2) have fraction \(O_D(\ell^{-D})\) and cost \(U = O(\ell^2)\), contributing \(O_D(\ell^{2 - D}) = o(1)\). At \(\alpha=0\), \(U\le T\,\mathbf1_{\{a\ne\widehat a_{c_*}\}}\). The bound on the full restarted scan, restricted to the product cohort, gives \(\mathbb E_\ell[U]=O_\varepsilon(2^{-(4167/28024-\varepsilon)\ell})\). \(\square\)

\protect\phantomsection\label{65-unconditional-asymptotic-localization-at-one-center}{}

\subsubsection*{5.2. Unconditional asymptotic localization at one center}\label{52-unconditional-asymptotic-localization-at-one-center}

At \(c=c_*\), let \(\widehat a(N)\) be the nearest integer of the required midpoint parity to \(\sqrt N+(\log_2 N)^2/64\), taking the larger integer at a tie.

\textbf{Theorem (one-center exceptional set).} Pair each prime \(p_i\) with \(c=c_*\) and \(q_i=p_{i+\lfloor c\sqrt{p_i}\rfloor}\). Let \(X\) denote the scale of the smaller prime. For every \(\varepsilon>0\) there are \(C_\varepsilon\) and \(X_0(\varepsilon)\) such that for all \(X\ge X_0(\varepsilon)\),

\[\fitmath{\#\left\{i:X\le p_i\le2X,\ \widehat a(p_iq_i)\ne(p_i+q_i)/2\right\}
\le C_\varepsilon X^{9845/14012+\varepsilon}.}\]

In particular the fraction of starting primes that miss the \textbf{single rounded center} is \(O_\varepsilon(X^{-4167/14012+\varepsilon})\). In the exact \(\ell\)-bit product cohort the corresponding fraction is \(O_\varepsilon(2^{-(4167/28024-\varepsilon)\ell})\). For every fixed \(0<D<4/c\), the dyadic count bound also holds for the set of starts where \textbf{at least one} integer rank in \(|k-c\sqrt p|\le D\sqrt p/(\log p)^2\) misses the single center for its product. For three centers the analogous assertion holds for \(0<D<12/c\). In these uniform statements the constants may also depend on \(D\). The constants and onset of these asymptotic bounds are unevaluated.

The estimate for individual starts follows from the block count and midpoint formula (5.4) below. For the indicated rank band, \(|k-c\sqrt p|\le D\sqrt p/(\log p)^2\) bounds the leading displacement by \(cD/4+o(1)\), strictly inside \((-1,1)\) when \(D<4/c\) and \((-3,3)\) when \(D<12/c\). The restart estimate at this critical coefficient is (1.17).

\subsubsection*{5.3. Certifying whole blocks with two prime counts}\label{53-certifying-whole-blocks-with-two-prime-counts}

Write \(g(p,x)=(p+x)/2-\sqrt{px}-c_*^2(\log(px))^2/32\). For \(s=1\) or \(3\) and all sufficiently large \(p\), there are unique roots \(x_-(p),x_+(p)>p\) with \(g(p,x_\pm)=\pm s\) on the increasing branch. Indeed \(g(p,p)<-s\), its \(x\)-derivative at \(x=p\) is negative, its second \(x\)-derivative is \(\sqrt p/(4x^{3/2})+c_*^2(\log(px)-1)/(16x^2)>0\), and \(g(p,x)\to\infty\). Both roots increase with \(p\) since \(\partial_p g<0\) for \(x>p\). Rounding a tie upwards gives the exact success interval \(-s<g(p,q)\le s\), or \(\pi(x_-(p_i))<i+k_i\le\pi(x_+(p_i))\).

For a block of ordinals \(u\le i\le v\) of size \(n\), let \(k_-\le k_i\le k_+\), \(A=\pi(x_-(p_v))\) and \(B=\pi(x_+(p_u))\). An early miss requires \(i\le A-k_-\), and a late miss requires \(i>B-k_+\). Thus the miss count is at most \(\min(n,[A-k_- -u+1]_0^n+[v+k_+-B]_0^n)\), where \([z]_0^n=\min(n,\max(0,z))\). Outward bounds for \(A\) and \(B\) give the same certificate.

Fix \(0<\lambda<12/c_*\) and use blocks of width \(\lfloor\lambda\sqrt X/\log X\rfloor\) on \((X,2X]\). At the nominal rank, two endpoint comparisons certify \textbf{every starting prime in a block} for the three centers \(\widehat a-2,\widehat a,\widehat a+2\), with at most \(O_{\lambda,\varepsilon}(X^{2839/14012+\varepsilon})\) unresolved blocks among \(\asymp_\lambda\sqrt X\log X\). Consequently the fraction of prime starts in the unresolved prefixes and suffixes is \(O_{\lambda,\varepsilon}(X^{-4167/14012+\varepsilon})\). The same assertion holds for the single rounded center when \(0<\lambda<4/c_*\). The first bit length for which these bounds guarantee a majority is unspecified.

For the analytic estimate one can use explicit inner endpoints for the partner. Put \(W(t)=\sqrt t/\log t\), \(m(t)=t+c_*\sqrt t\log t\), and choose \(\lambda<\xi<4s/c_*\). On a block \((a,b]\) take \(V=m(b)-\xi W(b)\) and \(U=m(a)+\xi W(a)\). The functions \(m\pm\xi W\) increase for large \(X\). Every partner in \((V,U]\) has the form \(m(p)+yW(p)\) with \(|y|\le\xi\) and hence \(g(p,q)=c_*y/4+O_{\xi}((\log X)^{-2}+(\log X)^3/\sqrt X)\), strictly between \(-s\) and \(s\). The two sufficient inequalities are \(\pi(V)-\pi(a)\le\lfloor c_*\sqrt a\rfloor\) and \(\pi(U)-\pi(b)\ge\lfloor c_*\sqrt b\rfloor\). Since \(b-a\le\lambda\sqrt X/\log X\), the corresponding mean counts \((V-a)/\log a\) and \((U-b)/\log b\) lie on the safe sides of those ranks by at least \((\xi-\lambda-o(1))\sqrt X/(\log X)^2\).

A surviving tail forces a prime-count error of order at least \(\sqrt X/(\log X)^2\) at one edge. Moving the starting integer and the partner cutoff together by one changes the count by at most one. Each unresolved full block therefore contains \(\gg_\lambda\sqrt X/(\log X)^2\) exceptional integer starts for one fixed interval length. Distinct blocks supply disjoint starts. Guth and Maynard\textquotesingle s almost-all short-interval theorem already makes the unresolved fraction tend to zero. Lemma 3, equation (3.3), counts the exceptional integer starts for all these lengths simultaneously and gives the displayed power saving. \href{https://arxiv.org/html/2405.20552v2\#S1}{Guth and Maynard, Corollary 1.4}

\subsubsection*{5.4. Simultaneous predictions on growing intervals}\label{54-simultaneous-predictions-on-growing-intervals}

\emph{Proof of Theorem 3.} Let \(P=\sqrt X\) and \(e=P/(S^3L)\). Write \(E(n,h)=\pi(n+h)-\pi(n)-h/\log n\). Divide the integers in \((X,3X]\) into blocks of \(\lfloor P\rfloor\) consecutive integers. Mark a full block if it contains an \(n\) with \(|E(n,h)|>e\) for some \(0\le h\le10PSL\), and mark any partial end block. At fixed \(h\) a unit translation changes the prime count by at most one and the smooth mean by \(O(h/(XL^2))=o(1)\). Starting at a witness and moving toward the farther end of its block therefore gives \(\gg e\) distinct integers with \(|E(n,h)|>e/2\). For large \(X\) all of them are exceptional in (3.3). Since the blocks are disjoint and \(e=X^{1/2-o(1)}\), at most \(O_{\nu,\varepsilon}(X^{\theta_0-1/2+\varepsilon})\) blocks are marked.

Take any prime \(p=p_i\) in an unmarked block, put \(L_p=\log p\), and let \(1\le k\le K=\lfloor3PS\rfloor\). At lengths \(\max(0,(k-2e)L_p)\) and \((k+2e)L_p\), the prime counts are respectively below \(k\) and at least \(k\). Both lengths lie in the range of (3.3). Thus for \(q=p_{i+k}\) we have \(q-p=kL_p+O(P/S^3)\), simultaneously for all these ranks. Substituting in \(a-\sqrt{pq}=(q-p)^2/[2(\sqrt p+\sqrt q)^2]\), with \(a=(p+q)/2\), gives \[
a-z_c(pq)=\frac{L_p^2}{8}\left(\frac{k^2}{p}-c^2\right)+O_\nu(S^{-1}).
\tag{5.4}
\] The error in the span contributes \(O(L/S^2)\), and replacing the denominator by \(8p\) and \(\log(pq)\) by \(2L_p\) costs \(O(S^3L^3/P)\). At the nominal rank write \(\theta=c\sqrt p-\lfloor c\sqrt p\rfloor\). Then \(k^2/p-c^2=-2c\theta/\sqrt p+\theta^2/p\). On the unmarked blocks, (5.4) gives \(|a-z_c(pq)|\ll_\nu cL_p^2/\sqrt p+S^{-1}=o(1)\) uniformly for the allowed \(c\). The spacing between admissible centers is two, so the exact rounding condition is \(-1<a-z_c(pq)\le1\). A position can now fail only if its window meets a marked block. Each such block covers at most \(H+P+O(1)\) positions in length or integer count. This proves (1.16), including for windows crossing \(2X\). For prime positions, divide the integer bound by \(\pi(2X)-\pi(X)\sim X/L\).

For (1.17), let \(\Delta_p=p_{i+K}-p_i\) for \(p\in(X,2X]\). This largest rank dominates every allowed restart by monotonicity of (1.1). Fix \(PSL^2\le Y\le X^{3/5}\). If \(\Delta_p>Y\), then for each \(x\in[p,p+Y/2]\) the interval \((x,(1+Y/(16X))x]\) lies in \((p,p+Y]\), which contains fewer than \(K\) primes. Its primes contribute \(O(KL)=o(Y)\) to \(\psi\), and its higher prime powers contribute \(O((1+Y/P)L^2)=o(Y)\) by the spacing of powers of each exponent. Thus \([p,p+Y/2]\subset E_Y\) in (3.4). If several such intervals cover \(x\), their starting primes all lie between the earliest one, \(p_0\), and \(p_0+Y/2\). There are at most \(K\) of them because the \(K\)-th successor of \(p_0\) lies beyond \(p_0+Y\). Integrating this bound on the overlap gives \[
\frac{Y}{2}\,\#\{p\in(X,2X]:\Delta_p>Y\}\le K\,|E_Y|.
\tag{5.5}
\]

Take \(r=r_0\) and use (3.5) with the exponent \(f_0=2r_0-1\) proved after Lemma 3. Every span \(\Delta_p\) is at most \(X^{3/5}\) for large \(X\), since Guth and Maynard\textquotesingle s Corollary 1.3 supplies \(\gg X^{3/5}/L>K\) primes in every following interval of that length for \(X<p\le2X\). On \(Y<\Delta_p\le2Y\) with \(Y\ge PSL^2\) the full scan costs \(O(Y^2/X)\). By (3.5) and (5.5), the sum of its \(r\)th powers in the bin is \[\fitmath{\ll_{\nu,r,\varepsilon} (Y^2/X)^r\frac{K}{Y}X^{\theta_0+\varepsilon}(P/Y)^{2r-1}
=\frac{K}{P}\,O_{\nu,r,\varepsilon}(X^{\theta_0+\varepsilon}).}\] There are \(O(\log X)\) bins and \(K/P=X^{o(1)}\). Spans at most \(PSL^2\) cost \(O(1+S^2L^4)=X^{o(1)}\) apiece. Only the \(O_{\nu,\varepsilon}(X^{\theta_0+\varepsilon})\) prime starts in marked blocks can incur a restart. The short spans on those starts and the sum over all long-span bins thus contribute \(O_{\nu,\varepsilon}(X^{\theta_0+\varepsilon})\) in total, absorbing subpower factors into \(\varepsilon\). Dividing by \(\pi(2X)-\pi(X)\sim X/L\) gives (1.17) at \(r_0\). For \(1\le r\le r_0\) use \(B^r\le B^{r_0}\). For the prescribed-block corollary, restrict the same nonnegative sum to \((X,X+X^\gamma]\). Its prime count is \(\sim X^\gamma/L\) since \(\gamma>\theta_0>17/30\), by the pointwise short-interval prime number theorem (subdividing longer intervals if necessary). Divide by this count and absorb \(L\) into \(X^\varepsilon\). Both mean-cost statements follow from \(B\le B^r\). \(\square\)

There is also an almost-everywhere conclusion along dyadic scales. Fix \(0\le\gamma<3/2-\theta_0\) and put \(X=2^j\). After writing \(x=Xu\), the exceptional directions \(u\in(1,2)\) at this scale are covered by \(O_{\nu,\varepsilon}(X^{\theta_0-1/2+\varepsilon})\) intervals of length \(O(X^{\max(\gamma,1/2)-1})\). For every \(v>(\theta_0-1/2)/(1-\max(\gamma,1/2))\) the sum of the \(v\)-th powers of these lengths over \(j\) converges if \(\varepsilon\) is small enough. The set of \(u\) with infinitely many misses thus has Hausdorff dimension at most this ratio, which is strictly less than one. Consequently for almost every \(u\) all sufficiently large windows \((2^ju,2^ju+2^{j\gamma}]\) succeed throughout.

\protect\phantomsection\label{single-center-rh-proof}{}

\paragraph*{Proof of the single-center corollary}\label{proof-of-the-single-center-corollary}

Write \(\psi(t)=\sum_{n\le t}\Lambda(n)\). The Selberg--Prachar mean-square estimate under RH, in the case of modulus one, gives \(\int_x^{2x}|\psi(u+d)-\psi(u)-d|^2\,du\ll xd\log^2 x\) for \(1\le d\le x\). For integer \(d\) the integrand is constant on each half-open unit interval with integer endpoints. For an integer \(1\le H=o(X)\) it follows that \[
\sum_{X<n\le2X}\ \max_{0\le h\le H,\ h\in\mathbb Z}
|\psi(n+h)-\psi(n)-h|^2\ll XHL^4. \tag{5.4a}
\] Indeed, extend the length to a power of two between \(H\) and \(2H\). Each prefix is a disjoint union of at most \(O(\log(2H))\) dyadic subintervals. Apply Cauchy--Schwarz and sum the squares over all subintervals. At length \(d\) there are \(O(H/d)\) of them. Each costs \(O(XdL^2)\) after summing over \(n\), since the shifted starting points lie in a bounded union of dyadic ranges of size comparable to \(X\). Summing over the levels proves (5.4a). \hyperref[f-prachar]{Goldston and Yıldırım, (1.1)--(1.4)}

Take \(H=\lceil 10\sqrt X\,SL\rceil\) and \(u=\varepsilon_0\sqrt X/(SL)\), where \(\varepsilon_0>0\) is an absolute constant to be chosen. At most \(O_{\varepsilon_0}(\sqrt X\,S^3L^7)\) integer starts have maximum greater than \(u\). For \(X<p\le2X\) and \(h\le H\), replacing the logarithm of each prime in \((p,p+h]\) by \(\log p\) costs \(O(H^2/X)\). The number of possible bases of powers of exponent \(j\ge2\) is at most \(1+(H/j)X^{1/j-1}\). Weighting by \(O(L/j)\) and summing over \(j\ll L\) costs \(O(L^2+HL/\sqrt X)\). Both errors together are \(o(u)\) by the assumption on \(S\). At every remaining prime start we have, simultaneously at all integer lengths \(0\le h\le H\), \[\fitmath{(\log p)(\pi(p+h)-\pi(p))=h+O(u).}\] At \(H\) the count exceeds \(\lfloor S\sqrt p\rfloor\). At \(h=q_c-p\) it is exactly \(k=\lfloor c\sqrt p\rfloor\). Consequently \(\Delta=q_c-p=c\sqrt p\log p+O(u+L)\) throughout the stated range of \(c\).

Put \(a=(p+q_c)/2\). In the identity \(a-\sqrt{p q_c}=\Delta^2/[2(\sqrt p+\sqrt{q_c})^2]\), replacing the denominator by \(8p\) costs \(O(\Delta^3/X^2)\). Squaring the estimate for \(\Delta\) and using \(\log(pq_c)=2\log p+O(\Delta/X)\) now gives \[\fitmath{|a-z_c(pq_c)|\ll \varepsilon_0+\varepsilon_0^2+
        (SL^2+S^3L^3)/\sqrt X .}\] Choose \(\varepsilon_0\) small, then \(X\) large, so that this is less than \(1/2\). The true midpoint has the required parity. Thus a single rounding finds it for every allowed \(c\) at the same good start.

To charge the remaining starts, Theorem 3 of Carneiro, Milinovich and Soundararajan at \(\alpha=1\) supplies at least \(\sqrt x\) primes in \((x,x+3\sqrt x\log x]\) for every sufficiently large \(x\). Starting at \(p\), concatenate \(\lceil S\rceil\) such intervals. Their starts remain \(O(X)\) because \(S\sqrt X L=o(X)\), and each contains at least \(\sqrt p\) primes. Hence \(\Delta\ll S\sqrt X L\) even at an exceptional start. Formula (1.1) gives \(T(p,q_c)\ll S^2L^2\). Multiplying its \(r\)th power by the exceptional count gives \(O_r(\sqrt X S^{3+2r}L^{7+2r})\). Restrict this nonnegative sum to the prescribed block and divide by \(\pi(X+J)-\pi(X)\sim J/L\), uniformly in the stated range by the RH prime number theorem. This proves (1.18). \href{https://home.olemiss.edu/~mbmilino/PrimeGaps.pdf\#page=5}{Carneiro--Milinovich--Soundararajan, Theorem 3}

For the critical cohort put \(Z=2^{\ell/2}\). Appendix B places its prime starts in \([Z/2,Z]\) and counts \(\gg Z/\log Z\) of them. At fixed \(S>c_*\) the exceptional count just proved is \(O(\sqrt{Z}(\log Z)^7)\). At a good start \(a-\sqrt{pq}\le(\log_2(pq))^2/64+1/2<W_\ell+1\), which is the prefix condition of §5.1. A bad start costs at most \(O(\ell^2)\) square tests, so it contributes at most \(O_r(\ell^{2r})\) to the \(r\)th moment of the excess. Division by the cohort size proves the single-center bit-length bound.

For the sharper prefix estimate put \(P=\sqrt Z\). Every prime start of the cohort has \(Z/2\le p<Z\) for large \(\ell\). Write \(\tau=\ell-2\log_2p\in[0,2]\). Formula (5.3), or direct expansion of (1.11), gives uniformly \[\fitmath{h_\ell(p)-\lfloor c_*\sqrt p\rfloor\log p\gg P(\tau+1/\ell).}\] Indeed the leading difference divided by \(\sqrt p/(2\sqrt2)\) is \(\ell\sqrt{1+64d_\ell/\ell^2}-(\ell-\tau)\), with \(1\le d_\ell<2\) and an additive error in the original length \(O(\ell^2)\). At a miss the primes in the window contribute at most \(\lfloor c_*\sqrt p\rfloor\log(p+h_\ell(p))\) to \(\psi\). The change of logarithm and higher prime powers together cost \(O(\ell^3)\). The resulting deficit in \(\psi\) is \(\gg P(\tau+1/\ell)\).

Group \(\tau\) in \([0,1/\ell]\) and in dyadic ranges \([\rho,2\rho]\) starting at \(\rho=1/\ell\), using \(\rho=1/\ell\) for the first group also. Within each group \(h_\ell(p)\asymp P\ell\) varies by \(O(P\ell \rho)\) by (1.11). Cover its range from below by lengths \(h_0+j\Delta_h\), where \(h_0\) is the least integer length in the range and \(\Delta_h=\lfloor \eta P\rho\rfloor\) for a sufficiently small absolute \(\eta>0\). There are \(O(\ell)\) grid lengths. By monotonicity a miss has a deficit \(\gg P\rho\) at some grid length. This persists for every translated real start \(x\in[p,p+P/\ell^4]\) at that same length, since changing the two ends costs \(O(P/\ell^3)\) in total. At most \(O((P/\ell^4)/\ell)\) prime starts cover any such \(x\) by Brun--Titchmarsh. Hence the number of prime misses in the group is at most \(O(1/\ell)\) times the measure of real starts with a grid deficit.

Write \(E(x,d)=\psi(x+d)-\psi(x)-d\). On \(Z/3\le x\le 2Z\) the fixed-length RH estimate and the dyadic decomposition from (5.4a) give \[\fitmath{\int\max_j |E(x,h_0+j\Delta_h)|^2\,dx
 \ll ZP\ell^3\big(1+\rho\log^2(2\ell)\big).}\] The base length \(h_0\) costs \(O(ZP\ell^3)\). For the remaining increments apply the decomposition to \(O(\ell)\) adjacent intervals of length \(\Delta_h\). At each of \(O(\log(2\ell))\) levels the sum of the component lengths is \(O(P\ell \rho)\) and another factor \(O(\log(2\ell))\) comes from Cauchy--Schwarz. All translated integrals lie in a bounded number of dyadic ranges at scale \(Z\). Dividing by \((P\rho)^2\) bounds the exceptional measure. Summing the geometric series \(\sum \rho^{-2}=O(\ell^2)\) and \(\sum \rho^{-1}=O(\ell)\) gives total measure \(O(P\ell^5)\). The prime-start bound and cohort size \(\gg Z/\ell\) give miss probability \(O(\ell^5/P)\). On a miss the excess work is \(O(\ell^2)\) by the pointwise RH rank bound used above, proving the moment estimate.

\subsubsection*{5.5. Searching a range of coefficients without the rank}\label{55-searching-a-range-of-coefficients-without-the-rank}

Fix an odd semiprime \(N=pq\) with \(p<q\). Let \(r\in\{0,1\}\) be the midpoint parity determined by \(N\bmod4\) and put \(R_N(y)=r+2\lfloor(y-r+1)/2\rfloor\). As \(c\) ranges over \((0,C]\), the values \(\widehat a_c(N)=R_N(z_c(N))\) run through consecutive integers of this parity. The left endpoint \(R_N(\sqrt N)\) is attained for sufficiently small positive \(c\). Thus the exact number of distinct candidates is \[
1+\frac{R_N(z_C(N))-R_N(\sqrt N)}{2}
\ \le\ 1+\left\lceil\frac{C^2(\log N)^2}{64}\right\rceil .
\tag{5.6}
\] The upper bound follows by taking the difference of two floors. A candidate below \(\sqrt N\) can be skipped. The actual midpoint \(a=(p+q)/2\) is at least \(R_N(\sqrt N)\). Since a tie rounds upwards, the list contains \(a\) precisely when \(a\le z_C(N)+1\). Using \(a^2=N+(q-p)^2/4\) gives an exact criterion, valid for every pair of factors under consideration, \[
\exists\,0<c\le C:\widehat a_c(N)=a
\quad\Longleftrightarrow\quad
(q-p)^2\le 8u\sqrt N+4u^2,\qquad u=1+C^2(\log N)^2/32 .
\tag{5.7}
\]

On the family of Theorem 3, if a known cap \(C\) includes the true coefficient, failure of the whole list implies failure at that coefficient. Thus (1.17) also bounds the restart cost beyond the list. For fixed \(C\) the list itself takes at most \(O_C((\log N)^2)\) square tests. To measure its coverage when the pair has no prescribed rank, we next sample by numerical factor gap.

\textbf{Proposition 2 (Coverage with a bound on the factor gap).} Fix \(0<\delta<1/4\), put \(\beta=1-2\delta\), and give equal weight to all products in \[\fitmath{\mathcal F_\delta(X)=
\{N=pq:X<p<q\le2X,\ p,q\ \text{prime},\ q-p\le N^{1/2-\delta}\}.}\] Write \(L=\log X\), \(\kappa=\beta-1/2=1/2-2\delta\) and \(A_s=\int_1^2 v^s\,dv\). For any sequence \(C_X>0\) with \(C_X L=o(X^\kappa)\), as \(X\to\infty\), \[
\Pr_{\mathcal F_\delta(X)}\{\exists\,0<c\le C_X:\widehat a_c(N)=a\}
\ \sim\ \frac{A_{1/2}}{A_\beta}
          \sqrt{8+C_X^2L^2}\,X^{-(1/2-2\delta)} .
\tag{5.8}
\] In particular even testing the whole coefficient range in Theorem 3 reaches a proportion tending to zero in this ensemble. For the bit-length prefix \(W_\ell\) the hit proportion is asymptotic to \((c_*A_{1/2}/A_\beta)L X^{-\kappa}\). At the larger scale \(C_X L/X^\kappa\to\lambda\), \(0<\lambda<\infty\), the limiting fraction reached by the list is \[
F_\beta(\lambda)=
\frac{\int_1^2\min(v^\beta,\lambda\sqrt v)\,dv}{A_\beta}.
\tag{5.9}
\] This equals \(\lambda A_{1/2}/A_\beta\) for \(0<\lambda\le1\) and equals one for \(\lambda\ge2^\kappa\). At each fixed positive \(\lambda\) on this scale the list has \((\lambda^2/16+o(1))X^{2\kappa}\) distinct centers.

\emph{Proof.} For any fixed positive continuous \(f\) on \([1,2]\) and \(\sqrt X\ll h\ll X^\beta\), the number of prime pairs in the box with \(q-p\le h f(p/X)\) is asymptotic to \((Xh/L^2)\int_1^2 f(v)\,dv\). To see this for \(h\le X^{9/10}\), fix \(0<\eta<1/2\) and bracket the lengths \(h f(p/X)\) by a geometric grid with ratio \(1+\eta\) and \(O_{\eta,f}(1)\) points spanning \([h\min f,h\max f]\). Guth and Maynard\textquotesingle s Corollary 1.4 applies at each length for large \(X\). Outside \(O_{\eta,f}(X\exp(-L^{1/4}))\) integer starts, monotonicity gives a partner count of \((1+O(\eta)+o(1))h f(p/X)/\log p\) before clipping at \(2X\). Exceptional starts contribute at most \(O_{\eta,f}(X\exp(-L^{1/4})h)\) pairs. For \(h>X^{9/10}\), subdivide the interval after \(p\) into pieces of length \(X^{3/4}\). Corollary 1.3 applies to every full piece, \(\log y\sim\log p\) throughout, and the final piece has length \(o(h/L)\). In both ranges clipping at \(2X\) costs \(O_f(h^2)=o(Xh/L^2)\) pairs. The prime number theorem gives \(\sum_{X<p\le2X}f(p/X)/\log p\sim(X/L^2)\int_1^2 f(v)\,dv\) by approximation with step functions. Letting \(\eta\) tend to zero proves the count. \href{https://arxiv.org/html/2405.20552v2\#S1}{Guth and Maynard, Corollaries 1.3 and 1.4}

On \(\mathcal F_\delta(X)\) one has \(q/p=1+O(X^{\beta-1})\), so \(N^{\beta/2}=(1+o(1))p^\beta\) uniformly. Squeezing between gap bounds \((1\pm\eta)p^\beta\) gives \(|\mathcal F_\delta(X)|\sim A_\beta X^{1+\beta}/L^2\). Put \(D_X=\sqrt{8+C_X^2L^2}\). In both coefficient ranges \(\log N=2L+O(1)\), \(\sqrt N\sim p\) and \(u=O(1+X^{2\kappa})=o(X)\). Thus the square root of the right side of (5.7) is \((1+o(1))D_X\sqrt p\) uniformly. When \(C_X L=o(X^\kappa)\), the bounds \((1\pm\eta)D_X\sqrt p\) lie inside the prescribed gap cap for large \(X\). Their counts give a numerator asymptotic to \(A_{1/2}D_X X^{3/2}/L^2\), proving (5.8). The prefix hits precisely when \(a-\sqrt N<W_\ell+1\). The same squeeze applies with \(8(W_\ell+1)\sim c_*^2 L^2\), giving its stated constant.

If \(C_XL/X^\kappa\to\lambda>0\) is finite, write \(v=p/X\). The smaller of the two gap cutoffs is \((1+o(1))X^\beta\min(v^\beta,\lambda\sqrt v)\) uniformly. Indeed both expansions apply throughout \(q-p=O(X^\beta)\), which also contains the pairs counted by the comparison cutoffs. Applying the count above with this minimum as \(f\), then dividing by \(|\mathcal F_\delta(X)|\), proves (5.9). The difference of floors in (5.6) gives \(C_X^2(\log N)^2/64+O(1)\) centers, yielding the stated list size. \(\square\)

The same count describes the full Fermat scan on this ensemble. For fixed \(0<v\le1\), imposing the smaller gap cap \(vN^{\beta/2}\) multiplies the asymptotic number of pairs by \(v\). Thus \(R=(q-p)/N^{\beta/2}\) tends in distribution to the uniform law on \([0,1]\). From (1.1) and \(q/p=1+o(1)\), \[\fitmath{\frac{16T(p,q)}{N^{1/2-2\delta}}=R^2+o(1)}\] uniformly, so the limiting distribution function of the left side is \(\sqrt v\) on \(0\le v\le1\). At \(\delta\ge1/4\) every distinct odd-prime pair satisfying the gap cap obeys \((q-p)^2\le\sqrt N\). This gives \(a-\sqrt N=(q-p)^2/[4(a+\sqrt N)]\le1/8\), so \(R_N(\sqrt N)\) and the first parity-compatible center at or above \(\sqrt N\) both equal \(a\).

For comparison in bit operations, the same promise with \(0<\delta<1/4\) places \(q\) in \([\sqrt N,\sqrt N+N^{1/2-\delta}]\). Since \(q\asymp\sqrt N\), specifying its leading \(\lceil(\log_2 N)/4\rceil+O(1)\) bits gives binary intervals of width \(\asymp N^{1/4}\). Only \(O(1+N^{1/4-\delta})\) such intervals meet the promised range, allowing both bit lengths if it crosses a power of two. Coppersmith\textquotesingle s Theorem 4 recovers the factors in polynomial time in \(\log N\) given the correct leading bits. Trying the possible prefixes and checking the factors gives a deterministic \(N^{1/4-\delta+o(1)}\) bit bound. Together with the general exponent \(1/5\), this gives an existing comparison bound of \(N^{\min(1/5,\,1/4-\delta)+o(1)}\) for this class. \href{https://doi.org/10.1007/s001459900030}{Coppersmith, §11, Theorem 4} · \href{https://arxiv.org/abs/2105.11105}{Harvey and Hittmeir, Theorem 1.1}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{6. Finite censuses, block certificates, and finite-bit variance}\label{6-finite-censuses-block-certificates-and-finite-bit-variance}

\subsubsection*{\texorpdfstring{6.1. Dyadic prime check on \((10^6, 2 \cdot 10^6]\)}{6.1. Dyadic prime check on (10\^{}6, 2 \textbackslash cdot 10\^{}6{]}}}\label{61-dyadic-prime-check-on-106-2-cdot-106}

There are \(70{,}435\) primes in \((10^6,2\cdot10^6]\). A sieve extending beyond the upper endpoint gives the following exact test counts for three rank rules. Run \texttt{python3\ -B\ -m\ unittest\ -v\ test\_fermat\_rank\_census.FermatRankCensusTest.test\_dyadic\_work} to reproduce this block.

\begin{itemize}
\tightlist
\item
  At \(k = 1\) (consecutive primes) and at \(k(p) = \lfloor \sqrt{p} / \log p \rfloor\), \textbf{every} one of the \(70{,}435\) semiprimes factored on the first parity-compatible center (\(\mathbb{E}[T] = 1.0000\), matching (1.5) and (1.6)).
\item
  At \(k(p) = \lfloor \sqrt{p} \rfloor\), the exact mean was \(917{,}711 / 70{,}435 = 13.0292\) centers, compared with the leading smooth average \(\frac{1}{16}\mathbb{E}[(\log p)^2] = 12.6031\) plus the \(O(1)\) floor offset in (1.7).
\end{itemize}

\subsubsection*{6.2. Complete 20- through 56-bit window census and block certificates}\label{62-complete-20--through-56-bit-window-census-and-block-certificates}

Using (5.1), any nondecreasing rank rule \(k_i = k_\ell(p_i)\) admits fast certified upper and lower bounds on misses without testing individual midpoints: on a block of one-based prime indices \(s \le i \le t\) of length \(n = t - s + 1\), monotonicity of \(Q_\ell(p)\) implies that the block miss count \(M_{s, t} = \#\{s \le i \le t : i + k_i > \pi(Q_\ell(p_i))\}\) satisfies

\[
\max\bigl(0, \min(n, t + k_s - \pi(Q_\ell(p_t)))\bigr)
\le M_{s, t} \le
\max\bigl(0, \min(n, t + k_t - \pi(Q_\ell(p_s)))\bigr),
\tag{6.1}
\]

with equality at \(n = 1\). At \(\ell = 52\), blocks of \(n = 8\) certify \(0 \le M \le 0\) across all \(1{,}099{,}812\) critical-rank starts from endpoint prime counts alone.

Table 2 summarizes selected bit cells from the exact singleton census across \(\ell = 20, \ldots, 56\) (\texttt{fermat\_rank\_census.csv}). Each column evaluates its own exact product cohort \(\mathcal{S}_\ell(\alpha)\).

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 16\tabcolsep) * \real{0.1111}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Bits \(\ell\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(r(\ell) = (-\ell^2)\bmod 64\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Shift \(t_\ell(1/2)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Shift \(t_\ell(1)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Starts at \(c_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Misses at \(c_*\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Miss rate (\(\alpha = 0\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Miss rate (\(\alpha = 1/2\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Miss rate (\(\alpha = 1\))
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
24 & 0 & \(-0.782\) & \(-0.286\) & 141 & 1 & 0.709\% & 1.408\% & 2.113\% \\
32 & 0 & \(-0.477\) & \(+0.015\) & 1,733 & 48 & 2.770\% & 10.791\% & 20.242\% \\
40 & 0 & \(-0.289\) & \(+0.203\) & 22,315 & 263 & 1.179\% & 8.770\% & 27.610\% \\
48 & 0 & \(-0.160\) & \(+0.331\) & 297,892 & 1,156 & 0.388\% & 6.944\% & 36.780\% \\
52 & 48 & \(-0.561\) & \(-0.065\) & 1,099,812 & 0 & 0.000\% & 0.027\% & 7.485\% \\
53 & 7 & \(-0.164\) & \(+0.328\) & 1,526,014 & 1,496 & 0.098\% & 5.218\% & 34.873\% \\
54 & 28 & \(-0.342\) & \(+0.152\) & 2,118,050 & 0 & 0.000\% & 1.020\% & 19.963\% \\
55 & 47 & \(-0.495\) & \(+0.000\) & 2,940,892 & 0 & 0.000\% & 0.146\% & 9.149\% \\
56 & 0 & \(-0.068\) & \(+0.424\) & 4,083,929 & 5,789 & 0.142\% & 5.927\% & 43.798\% \\
\end{longtable}\endgroup
}

Across all \(37\) bit cells \(\ell \in [20, 56]\) at the critical rank \(k(p) = \lfloor c_* \sqrt{p} \rfloor\), there are \(8{,}991\) misses out of \(14{,}622{,}382\) starts (\(0.0615\%\)), and \textbf{every single miss} in that range factors at the very next parity-compatible center (\(U = 1\)). Table 2 illustrates two concrete finite-size consequences of Theorem 2(2):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Mod-64 sawtooth oscillation.} The residue \(r(\ell)=(-\ell^2)\bmod64\) takes the twelve values \(0,7,15,23,28,31,39,47,48,55,60,63\). For \(\alpha=1\) and \(\ell=55\), we have \(r(55)=47\) and \(55^2+64+47=56^2\), so (1.13) gives \(t_{55}(1)=0\) exactly. At \(\ell=56\) the residue drops to zero and \(t_{56}(1)=56(1-\sqrt{3200}/57)=0.423888\ldots\). The interval \(0<\tau<t_{56}(1)\) occupies \(42.4\%\) of the coordinate \(\tau=\ell-2\log_2 p\). The logarithmic-integral ratio in (1.14) assigns it \(46.4\%\) of the prime-start mass. The census miss rates at 55 and 56 bits are \(9.149\%\) and \(43.798\%\), respectively.
\item
  \textbf{Delayed onset at \(\alpha = 1/2\).} Although \(\Phi_{\mathrm{cell}}(1/2) = (1 + 2^{-1/4})^{-1} = 54.321\%\) in the \(\ell \to \infty\) limit, the exact threshold \(t_\ell(1/2)\) in (1.13) remains strictly negative for \textbf{every} \(\ell \le 63\) (first grazing \(+0.0019\) at \(\ell = 64\) where \(r(64) = 0\), dipping back below zero on \(\ell = 65, \ldots, 71\) where \(r(\ell) \ge 7\), and reaching \(+0.0565\) at \(\ell = 72\)). Hence throughout \(\ell \le 56\), \(v_\ell(1/2) = 0\) in (1.14), and all observed \(\alpha = 1/2\) misses (\(5.927\%\) at \(\ell = 56\)) come from short-interval prime-count fluctuations around a positive mean margin rather than a crossed deterministic threshold.
\end{enumerate}

A separate sample at 20--56 bits used the six coefficients \(1\), \(c_*\), \(1.02014\), \(c_*(1+1/(2\ell))\), \(c_*(1+1/\ell)\) and \(1.04\). At each bit length the sample drew up to 96 starting primes uniformly without replacement from the intersection of the six cohorts. Each start supplied all six labeled products for the position test in (5.6). With \(C=1.10\), the median position, as a fraction of the distance from the first listed center to the last, was \(0.857\) over 20,604 labeled products. An apparent association between the generating rule and \(N\bmod 97\) did not replicate in a separate sample of 3,119 starts (randomization \(p=0.78\)). The statistic was mutual information between the rule and the residue conditional on bit length. The follow-up test used 399 permutations, reassigning distinct products within each start among the groups of rules that produced equal products. \hyperref[7-reproducibility]{Reproduction in §7}

\subsubsection*{6.3. Heuristic short-interval variance comparison}\label{63-heuristic-short-interval-variance-comparison}

To check the magnitude of those sub-threshold fluctuations at \(\ell \le 56\), one may compare the empirical miss counts in Table 2 against two standard probabilistic models for \(C_\ell(p) = \pi(p + h_\ell(p)) - \pi(p)\) around its smooth mean \(\mu_\ell(p) = \operatorname{li}(Q_\ell(p)) - \operatorname{li}(p)\):

\begin{itemize}
\tightlist
\item
  \textbf{Naive Cramér--Poisson variance} \(\sigma_{\mathrm{Pois}}^2 = \mu_\ell(p)\); and
\item
  \textbf{Montgomery--Soundararajan Gaussian short-interval variance} (\href{https://arxiv.org/abs/math/0409258}{\emph{Commun. Math. Phys.} \textbf{252} (2004), 589--617}), \[
  \sigma_{\mathrm{MS}}^2(p)
  = \mu_\ell(p) \left(1 - \frac{\log h_\ell(p)}{\log p} + \frac{1 - \log(2\pi) - \gamma_{\mathrm{Euler}}}{\log p}\right),
  \tag{6.2}
  \] the prime-count form of their variance \(h\,(\log(x/h) + 1 - \gamma_{\mathrm{Euler}} - \log 2\pi)\) for \(\psi(x + h) - \psi(x)\). At \(h_\ell(p) \asymp c_* \sqrt{p} \log p\) the correlation factor \(1 - \log h_\ell(p) / \log p\) is about \(1/2 - \log\log p/\log p\), and the negative constant \(1 - \log(2\pi) - \gamma_{\mathrm{Euler}} \approx -1.4151\) reduces the variance in the \(56\)-bit product cohort (\(\log p \approx 19.4\)) to about \(0.27\,\mu_\ell(p)\).
\end{itemize}

The model is evaluated by \texttt{fermat\_center\_variance\_model.py}. Integrating the normal tail \(\Phi\bigl((k_\ell(p) - 1/2 - \mu_\ell(p)) / \sigma\bigr)\) across \(\tau \in (0, 1]\) shows why arithmetic anti-clustering matters in finite-bit experiments: at \(\ell = 56\), naive Poisson variance predicts \(85{,}692\) misses at \(\alpha = 0\) (\(14.8\times\) the true \(5{,}789\)). With (6.2), and approximating the cohort by the primes in \([2^{\ell/2}/\sqrt2, 2^{\ell/2})\), the predicted miss rates at \(\alpha = 1/2\) are \(7.08\%\), \(4.41\%\) and \(6.11\%\) at \(\ell = 48, 53, 56\) (actual \(6.94\%\), \(5.22\%\), \(5.93\%\)). At \(\alpha = 1\) they are \(34.33\%\), \(34.64\%\) and \(44.20\%\) (actual \(36.78\%\), \(34.87\%\), \(43.80\%\)). The far tail at \(\alpha = 0\) fluctuates strongly between cells: (6.2) predicts \(1{,}283\), \(8\), \(918\) and \(1{,}727\) misses at \(\ell = 48, 52, 53, 56\), against \(1{,}156\), \(0\), \(1{,}496\) and \(5{,}789\). Neighboring starts share almost all of their counting interval, so tail misses arrive in long runs of consecutive starts and a cell\textquotesingle s count depends on a few such runs.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection*{6.4. Three centers at the critical successor rank}\label{64-three-centers-at-the-critical-successor-rank}

For \(k(p)=\lfloor c_*\sqrt p\rfloor\), round \(\sqrt N+(\log_2 N)^2/64\) to the nearest integer of the required midpoint parity, taking the larger integer at a tie. Call the result \(\widehat a\). Every one of the \textbf{2,846,083,894} starting primes in the 59- through 72-bit product cohorts has its true midpoint in \(\{\widehat a-2,\widehat a,\widehat a+2\}\). Testing this set costs at most three candidate-square checks per input in the family. The offline verification groups starting primes into blocks.

For a given \(p\), the successful successor ordinals form one interval. An early miss means the \(k\)-th successor has already arrived by the lower cutoff. A late miss means fewer than \(k\) successors have arrived by the upper cutoff. One endpoint prime count bounds the possible early misses by a prefix of each block, and another bounds late misses by a suffix. At 72 bits, 307,113 blocks certify 811,910,349 starts. Finer blocks certify every rank from \(k(p)-2{,}108\) to \(k(p)+2{,}038\) at each of those starts, with \(\widehat a\) evaluated on each new product. The starting cohort is defined using the nominal rank. The two endpoint inequalities are in §5.3. The counts are tabulated in \texttt{fermat\_three\_center\_blocks.csv}.

In each of the twelve product cohorts from 73 through 84 bits, the computation inspected a subinterval chosen to span approximately five eighths of the range of starting values. Refining the possible early and late tails on that subinterval certified every inspected start. At 73 bits this gives 709,549,907 certified hits among exactly 1,132,388,285 cohort starts, hence a lower bound of 62.6595\% on the whole-cohort hit fraction. The denominator comes from the prime ordinals at the two product boundaries. The reported percentage measures coverage of this chosen subinterval. The asymptotic bounds in §5 use no counts from these cohorts. \hyperref[7-reproducibility]{Certificate files and replay command in §7}

For each product bit length \(73\le\ell\le133\), published finite bounds on ordinary prime counts and exhaustive prime-gap data also give a lower bound on the proportion of \textbf{three-center} hits using cancellation alone. Write \(F=\operatorname{li}-\pi\). Successor spans that are persistently too long or too short would force successive changes in \(F\) to accumulate beyond its bounded range. At 73 bits this forces a neighborhood of 55 hits in each complete block of 5,137,591 starts. Allowing for the last incomplete block gives a hit fraction of at least \(0.000010644\), which permits a miss fraction of \(0.999989356\) from cancellation alone. At 133 bits the guaranteed hit fraction is \(0.000000016\), permitting a miss fraction of \(0.999999984\). These guarantees lie about five and eight orders of magnitude below the hit fraction of one certified at 59--72 bits. If an inspected run contains \(n\) of \(S\) starts, the remaining starts form at most two runs. With the block parameters \(B,r\) of Appendix A they therefore contribute at least \((2r+1)\max(0,\lfloor(S-n)/B\rfloor-1)\) additional disjoint hits. This gives 4,455 at 73 bits. The drop from 3,323 guaranteed hits per billion at 126 bits to 43 at 127 comes from the change from Büthe\textquotesingle s prime-count bound to Johnston\textquotesingle s. \hyperref[appendix-a-finite-cancellation-bounds]{Proof in Appendix A}

Tightening the allowed midpoint displacement gives a separate finite lower bound for the \textbf{single rounded center} throughout 73--133 bits. At 73 bits it guarantees 864 hits per billion, compared with 10,644 per billion when both neighbors are tested. \hyperref[finite-corollary-for-the-single-rounded-center]{Single-center argument in Appendix A}

Assuming the Riemann hypothesis, an explicit short-interval mean square bounds the three-center miss fraction at the nominal rank by \(14L^8/2^{\ell/4-1/2}\), where \(L=\ell\log(2)/2\). This bound falls below one from 217 product bits onwards. \hyperref[appendix-b-the-three-center-bound-under-rh]{Proof in Appendix B} · \href{https://arxiv.org/pdf/2206.00433\#page=2}{Cully-Hugill and Dudek, Theorem 1}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section*{7. Reproducibility}\label{7-reproducibility}

The complete 20- through 56-bit census (\texttt{fermat\_rank\_census.csv}), certified rational enclosures of \(c_*\) for floor-rank evaluation, and block-endpoint bounds (6.1) are implemented using only the Python standard library in \texttt{fermat\_rank\_census.py}, with unit tests in \texttt{test\_fermat\_rank\_census.py}.

\begingroup\scriptsize\begin{verbatim}
python3 -B -m unittest -v test_fermat_rank_census
python3 -B fermat_rank_census.py --output fermat_rank_census.csv
python3 -B fermat_rank_census.py --bits 32 48 52 56 --rule critical --block-size 8
\end{verbatim}
\endgroup

Running \texttt{python3\ -B\ fermat\_unconditional\_bounds.py} reproduces the cancellation bounds in §6.4 for both center budgets at each of the 61 bit lengths. It checks the exponents in (1.5a) and both rational bounds in Lemma 1, \(183/260\) and \(9845/14012\), the resulting exponent \(4167/28024\) per product bit, and the inequalities giving (3.5) and the \(31/25\) moment in (1.17), including the Bernstein coefficients and endpoint values on every tabulated branch used in (3.5) and the limiting moment \(r_0\). For the partial cohorts in §6.4, the mesh has width \(2^{\lfloor\ell/4\rfloor-4}\). The inspected interval starts at the first mesh point above \(\lfloor\sqrt{2^{\ell-1}}\rfloor\) and ends at the last mesh point at or below five eighths of the way from that start to \(\lfloor\sqrt{2^\ell-1}\rfloor\). The verifier groups eight cells per block and refines unresolved tails. The cohort denominator is the difference of the global prime ordinals of the last starts with products below \(2^\ell\) and \(2^{\ell-1}\).

To reproduce the full 59--72-bit block certificates in Bash, run the following command from the source directory. The two resolutions give the nominal ranks and the certified neighboring ranks reported in §6.4.

\begingroup\scriptsize\begin{verbatim}
python3 -B fermat_three_center_blocks.py --bits {59..72} --cells-per-block 1 4 \
  --output replay-three-center-blocks.csv
\end{verbatim}
\endgroup

The archive supplies \texttt{fermat\_three\_center\_partial.csv} for the saved certificates and \texttt{fermat\_three\_center\_boundaries.csv} for the exact boundary ordinals. In Bash the following command combines the two tables and reports the hit lower bounds.

\begingroup\scriptsize\begin{verbatim}
python3 -B fermat_three_center_partial.py --bits {73..84} --summary
\end{verbatim}
\endgroup

The same program regenerates the prime counts by segmented sieving when run without \texttt{-\/-summary}. With \texttt{-\/-boundaries} it recomputes the boundary ordinals using SymPy\textquotesingle s exact prime-counting function. The sampling experiment in §6.2 uses \texttt{fermat\_census\_diagnostics.py}, which records the sampling and permutation seeds.

\section*{Appendix A. Finite cancellation bounds}\label{appendix-a-finite-cancellation-bounds}

For product bit lengths \(73\le\ell\le133\) put \(c=c_*\), \(k_i=\lfloor c\sqrt{p_i}\rfloor\), \(f(i)=i+k_i\) and \(q_i=p_{f(i)}\). Each odd prime start in \(2^{\ell-1}\le p_iq_i<2^\ell\) has equal weight. We prove the finite lower bounds for one and three centers in §6.4.

\subsubsection*{The cancellation}\label{the-cancellation}

Write \(F(x)=\operatorname{li}(x)-\pi(x)\) and \(D_i=F(q_i)-F(p_i)\). Since \(\pi(q_i)-\pi(p_i)=k_i\),

\[\fitmath{D_i=\int_{p_i}^{q_i}\frac{du}{\log u}-k_i,\qquad
\sum_{j=0}^{m-1}D_{f^j(i)}=F(p_{f^m(i)})-F(p_i).}\]

The first identity expresses the error in the predicted span in units of prime rank. The second makes a run of large errors of the same sign expensive. If the oscillation of \(F\) on the relevant primes is at most \(E\), that run can accumulate at most \(E\) before its sign or size must change.

\subsubsection*{From a small increment to a hit}\label{from-a-small-increment-to-a-hit}

Put \(Z=2^{\ell/2}\), \(X=Z/2\), \(P=\sqrt X\) and \(L=\log Z\), and take \(X\le p=p_i\le Z\). In the stated bit range \(L>25\) and \(P/L^2>2\). We show that \(|D_i|\le 10P/L^2\) suffices. Write \(L_p=\log p\) and \(h_\pm=\sqrt p(cL_p\pm 11/L)\). The integral over \((p,p+h_-]\) is at most \(h_-/L_p\le c\sqrt p-11P/L^2<k_i-10P/L^2\). Over \((p,p+h_+]\) it is at least

\[\fitmath{\frac{h_+}{L_p+h_+/p}\ge\frac{h_+}{L_p}-\frac{h_+^2}{pL_p^2}
>c\sqrt p+11P/L^2-2>k_i+10P/L^2 .}\]

Consequently \(v=(q_i-p)/\sqrt p\) satisfies \(|v-cL_p|\le11/L\). Set \(z=(q_i-p)/p\). The displacement of the midpoint from the real prediction is

\[\fitmath{g=\frac{v^2}{2(1+\sqrt{1+z})^2}-\frac{c^2}{32}\big(2L_p+\log(1+z)\big)^2 .}\]

As \(v\le1.05L\) and \(z\le1.05L/P\), comparison of the two terms with \(v^2/8\) and \(c^2L_p^2/8\) gives

\[\fitmath{|g|\le\frac{11(2.06+11/L^2)}8+
\frac{v^2z}8+\frac{1.03^2(4Lz+z^2)}{32}<2.9 .}\]

For the last inequality one may use \(L\ge25\), \(P=e^{L/2}/\sqrt2\) and the decrease of \(L^3/P\) and \(L^2/P\) there. This is inside the exact successful interval \(-3<g\le3\).

\subsubsection*{Frequency of small increments}\label{frequency-of-small-increments}

Suppose the relevant consecutive prime gaps are at most \(G\). Take

\[\fitmath{K=\lceil1.03\sqrt Z\rceil,\quad A=G/\log X,\quad t=5P/L^2,\quad
m=\lceil E/t\rceil,\quad r=\lfloor t/A\rfloor-1,\quad
B=1+(m-1)K+2r.}\]

For \(d\) successive ordinal steps beginning at \(i\), put \(s=k_{i+d}-k_i\). Increasing the starting ordinal by \(d\) increases the partner ordinal by \(d+s\). Over \(d\) gaps the change in \(F\) belongs to \([-d,d(A-1)]\). Subtract the two such bounds at the start and at the partner to obtain

\[\fitmath{-Ad-s\le D_{i+d}-D_i\le Ad+(A-1)s .}\]

Here \(A>1\), and \(s\le1\) for \(d=1\) and for \(1\le d\le r\). Indeed the change in \(c\sqrt p\) is at most \(cdG/(2P)\), which is less than one in each case. For \(d\le r\) use \(rG\le t\log X\). Thus adjacent increments differ by at most \(2A<2t\), and increments at ordinal distance at most \(r\) differ by at most \(A(r+1)\le t\).

Every \(1+(m-1)K\) consecutive starts under consideration contain some \(i\) with \(|D_i|\le t\). Otherwise their increments all exceed \(t\) in absolute value and have the same sign by the adjacent-step bound. Start at the first ordinal and follow \(f\) for \(m\) steps. The first \(m\) starts lie in the block because every step advances at most \(K\) ordinals. Their increments sum to more than \(mt\ge E\) in absolute value, contradicting cancellation. The last partner is included in the range of the bound for \(F\).

Now take any block of \(B\) consecutive starts and omit \(r\) ordinals at each end. A small increment in the middle gives \(2r+1\) starts in the original block with \(|D_j|\le2t\), hence \(2r+1\) hits. In any contiguous set of \(S\) eligible starts this proves

\[\fitmath{\#\{\mathrm{hits}\}\ge(2r+1)\lfloor S/B\rfloor .}\]

\subsubsection*{Unconditional inputs and cohort boundaries}\label{unconditional-inputs-and-cohort-boundaries}

For \(73\le \ell\le123\) use \(G=1476\), the published maximum gap below \(4\cdot10^{18}\). For \(124\le \ell\le133\) use \(G=1724\) from the Prime Gap Search project\textquotesingle s exhaustive range through \(10^{20}\). Its next record, 1854, starts above \(10^{20}\). These are bounds on consecutive primes in a specified range, independent of the successor rule studied here. \href{https://www.ams.org/mcom/2014-83-288/S0025-5718-2013-02787-1/S0025-5718-2013-02787-1.pdf}{Oliveira e Silva, Herzog and Pardi, Table 8} · \href{https://primegap-list-project.github.io/fully-analyzed/}{Project coverage} · \href{https://t5k.org/notes/GapsTable.html}{Maximal-gap table} · \href{https://github.com/briankehrig/prime-gaps-cuda}{Search implementer\textquotesingle s verification of gaps of size at least 1,200}

For \(\ell\le126\) take \(E=3.2P/L\). Büthe\textquotesingle s Theorem 2 gives \(0<F(x)\le(\sqrt x/\log x)(1.95+3.9/\log x+19.5/\log^2x)\) up to \(10^{19}\). Substitution of \(X\le x\le1.01Z\) gives the asserted oscillation. For \(127\le \ell\le133\) take \(E=0.12PL\). Johnston\textquotesingle s unconditional finite-range theorem gives \(|F(x)|<\sqrt{x}\log x/(8\pi)\) for \(2657\le x\le1.101\cdot10^{26}\). Twice the maximum on our range is less than \(0.12PL\). The change of input accounts for the weaker numerical guarantee at 127 bits. \href{https://arxiv.org/pdf/1511.02032\#page=2}{Büthe, Theorem 2, (1.9)--(1.10)} · \href{https://link.springer.com/article/10.1007/s11139-022-00616-x}{Johnston, Theorem 3.2}

All cohort starts lie in \([X,Z]\). In fact \((X,Z]\) has at least \(X/L-E>K\) primes, so a start below \(X\) has \(q\le Z\) and misses the lower product boundary. For \(\ell\le132\), every partner of a cohort start is within \(GK<0.01Z\) of its start, since \(Z+GK\) is below the applicable verified gap limit. At 133 bits apply the argument just to \(1.42X<p\le1.90X\), where \(1.90X+GK<10^{20}\). For every bit length these interior starts belong to the true cohort since \(p^2>2X^2\) and \(pq\le1.90X\cdot1.01Z<4X^2\). They number at least \(0.48X/L-E> S_0=0.47X/L\). The full cohort is contiguous by the strict increase of \(p_iq_i\) and contains at most \(1.04X/L\) starts, by integration over \([X,Z]\) and the bound for \(F\).

For \(\ell\le132\) the hit fraction is at least \((2r+1)(1/B-1/S_0)\) by the block count on the whole cohort. At 133 bits the same count on the interior interval gives the numerator \((2r+1)\lfloor S_0/B\rfloor\) and \(1.04X/L\) bounds the full denominator. The floor and ceiling evaluations in §6.4 are certified with rational enclosures of \(\log2\) and fourth roots of powers of two.

\subsubsection*{Finite corollary for the single rounded center}\label{finite-corollary-for-the-single-rounded-center}

At each of the same 61 bit lengths the block argument also guarantees hits at \(\widehat a\) itself. At 73 bits it gives at least 795 such starts and at least 864 per billion. At 128 bits the corresponding bounds are 370,798,254 starts and 3 per billion. At 133 bits they are 1,733,460,498 starts and 1 per billion. Each fraction is rounded down independently of the absolute count.

To prove the corollary, set \(t_1=3P/(2L^2)\) and take \(h_\pm=\sqrt p(cL_p\pm7/(2L))\). The same two integral bounds bracket \(q_i-p\) whenever \(|D_i|\le2t_1\). There is room for both the rank floor and the upper integral error since \((7/2-3)P/L^2>2\) in all these cohorts. Substitution of \(7/2\) for \(11\) in the displacement bound gives \(|g|<0.93\), inside the exact single-center interval \(-1<g\le1\). Take \(t=t_1\) when computing \(m,r,B\) and leave the prime-count and gap estimates as above. The same cancellation and block count now prove the asserted single-center guarantees. \texttt{fermat\_unconditional\_bounds.py}

\section*{Appendix B. The three-center bound under RH}\label{appendix-b-the-three-center-bound-under-rh}

Use the same nominal rank and bit cohort as in Appendix A. For \(L=\ell\log(2)/2\ge60\) put \(P=2^{\ell/4-1/2}\). We prove under the Riemann hypothesis that the fraction of three-center misses is at most \(\min(1,14L^8/P)\).

\subsubsection*{The size of the product cohort}\label{the-size-of-the-product-cohort}

Write \(Z=2^{\ell/2}=e^L\), \(X=Z/2=P^2\). We have \(L\ge60\) and \(1.02<c<1.03\). For \(X\le t\le Z\), the explicit inequalities of Rosser and Schoenfeld give

\[\fitmath{t/L<\pi(t)<1.04t/L.}\]

Indeed \(\pi(t)>t/\log t\) for \(t\ge17\), and \(\pi(t)<(t/\log t)(1+3/(2\log t))\) in this range. Use \(\log t\ge L-\log2\) in the upper estimate. There are more than \(0.96X/L>c\sqrt Z\) primes in \((X,Z]\). A start below \(X\) therefore has \(q\le Z\) and \(pq<2^{\ell-1}\). Every start in the cohort lies in \([X,Z]\), since \(q>p\). Conversely, for \(1.42X<p\le1.90X\), the partner is at most \(Z\) because \((1.90X,Z]\) contains more than \(0.024X/L>c\sqrt Z\) primes. For these starts \(2X^2<pq<4X^2\). Their number exceeds \((1.90-1.04\cdot1.42)X/L\), so the cohort has at least \(0.42X/L\) starts. \href{https://doi.org/10.1215/ijm/1255631807}{Rosser and Schoenfeld, Theorem 1 and Corollary 1}

\subsubsection*{Converting the mean square into a count of prime starts}\label{converting-the-mean-square-into-a-count-of-prime-starts}

Write \(\vartheta(t)=\sum_{s\le t,\,s\text{ prime}}\log s\) and \(G(y,\delta)=\vartheta((1+\delta)y)-\vartheta(y)-\delta y\). Under RH, Cully-Hugill and Dudek prove for \(Z\ge10^8\) and \(0<\delta\le10^{-8}\) that

\[\fitmath{\int_1^Z |G(y,\delta)|^2\,dy<202\,\delta Z^2L^2.}\]

Take the fixed grid \(\delta=j\eta\) with \(\eta=5/(2PL)\) and

\[\fitmath{\lfloor0.28L^2\rfloor-2\le j\le\lceil0.412L^2\rceil+2 .}\]

There are at most \(0.132L^2+7\le0.134L^2\) points, all with \(0<\delta\le1.04L/P<10^{-8}\) since \(P=e^{L/2}/\sqrt2\) and \(L\ge60\). For any integer \(p\in[X,Z]\) and \(y\in[p-1,p]\), moving the lower endpoint changes at most one prime weight, and moving the upper endpoint changes at most two. Every weight is at most \(L+1\). Including the linear term gives \(|G(y,\delta)-G(p,\delta)|<4L\). Since \(P>40L^2\), each integer with \(|G(p,\delta)|>4.5P/L\) contributes a full unit interval to \(\{|G(y,\delta)|>4.4P/L\}\). These intervals have disjoint interiors. \href{https://arxiv.org/pdf/2206.00433\#page=2}{Cully-Hugill and Dudek, Theorem 1}

For a fixed grid point the number of such integers is at most

\[\fitmath{\frac{L^2}{4.4^2 P^2}\,202\,\delta Z^2 L^2
\le \frac{202\cdot4\cdot1.04}{4.4^2}\,P L^5 .}\]

Taking the union over the grid multiplies this bound by at most \(0.134L^2\). This also bounds the number of exceptional prime starts, even though the sampled starts are selected by primality and product bit length.

\subsubsection*{Bracketing the successor and its midpoint}\label{bracketing-the-successor-and-its-midpoint}

Fix a prime start outside that union and put \(L_p=\log p\), \(k=\lfloor c\sqrt p\rfloor\) and \(\delta_0=cL_p/\sqrt p\). The grid contains \(\delta_-=(\lfloor\delta_0/\eta\rfloor-2)\eta\) and \(\delta_+=(\lceil\delta_0/\eta\rceil+2)\eta\). Indeed \(\delta_0/\eta\) lies between \(2c(L-\log 2)L/(5\sqrt2)>0.28L^2\) and \(2cL^2/5<0.412L^2\). Both lengths \(\delta_\pm p\) differ from \(c\sqrt p\,L_p\) by between \(2\eta p\) and \(3\eta p\) on the indicated sides, and \(2\eta p\ge5P/L\).

At \(\delta_-\) the sum of prime weights is at most \(c\sqrt p\,L_p-0.5P/L<kL_p\), using \(0.5P/L>L_p\) to absorb the floor. Every prime counted weighs at least \(L_p\), so fewer than \(k\) successors have arrived. At \(\delta_+\) the sum is at least \(c\sqrt p\,L_p+0.5P/L\). Every prime counted weighs at most \(L_p+\delta_+\), and \(0.5P/L>3L>c\sqrt p\,\delta_+\). Hence at least \(k\) successors have arrived. With \(\Delta=q-p\) and \(v=\Delta/\sqrt p\) this proves

\[\fitmath{|\Delta-c\sqrt p\,L_p|\le3\eta p,\qquad |v-cL_p|\le3\eta\sqrt p\le D/L,\qquad D=15\sqrt2/2 .}\]

Put \(z=\Delta/p\) as in Appendix A. Then \(v\le1.04L\) and \(z\le1.04L/P\). The Fermat displacement \(a-\sqrt{pq}=(\sqrt q-\sqrt p)^2/2\) equals \(v^2/[2(1+\sqrt{1+z})^2]\). It differs from \(v^2/8\) by at most \(v^2z/8\), since \((1+\sqrt{1+z})^2\le4(1+z)\). The predicted shift \(H(pq)=c^2(2L_p+\log(1+z))^2/32\) differs from \(c^2L_p^2/8\) by at most \(c^2(4Lz+z^2)/32\). Finally,

\[\fitmath{\frac{|v^2-c^2L_p^2|}{8}
\le\frac{(D/L)(2cL+D/L)}8<2.74 .}\]

The preceding two approximation errors sum to less than \(0.01\) for \(L\ge60\) by substitution of \(P=e^{L/2}/\sqrt2\) (both \(L^3/P\) and \(L^2/P\) decrease there). Thus the midpoint error \(g=a-\sqrt{pq}-H(pq)\) satisfies \(|g|<2.75\) on every good start, inside the exact three-center interval \((-3,3]\). Dividing the exceptional count by \(0.42P^2/L\) gives the claimed coefficient since \(202\cdot4\cdot1.04\cdot0.134/(4.4^2\cdot0.42)<14\).

\textbf{Acknowledgement.} OpenAI Codex and ChatGPT assisted with the mathematical arguments, arithmetic checks and preparation of this manuscript, with additional assistance from Anthropic\textquotesingle s Claude. The author reviewed all AI-assisted material and takes full responsibility for the manuscript.

\section*{Lean formalization}\label{lean-formalization}

The three selected declarations cover the prime-rank averages and moments of Theorem 1, the transition law of Theorem 2 and the simultaneous prediction and restart estimates of Theorem 3. The sharp mean-work clause in Theorem 1 retains its RH hypothesis. The propositions, corollaries and Appendices A and B lie outside the selection.

The \href{https://github.com/shaikidris/fermat-prime-rank-palomar/tree/877ba8075be57907e6c7b66fe35182480834caf8}{Lean 4 source at commit 877ba8075b} includes the statements in \texttt{Challenge.lean}, the proofs in \texttt{Solution.lean} and the selection in \texttt{comparator.json}. The formal proofs use a pinned GRH library for analytic inputs and follow a different route in places. This version is publicly registered in the Palomar registry as \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-19-000130&version=1}{PALOMAR-2026-12-19-000130 v1} (19 December 2026), and the \href{https://github.com/shaikidris/fermat-prime-rank-palomar/actions/runs/49358207076}{Linux verification run} passed.

\section*{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \protect\phantomsection\label{f-alpoge}{}L. Alpöge. Announcement of a Lean proof of the Riemann hypothesis and its Dirichlet analogue (2026). \href{https://alpo.ge/remark.pdf}{Author's announcement}
\item
  D. Bazzanella. \emph{Primes in almost all short intervals. II.} Boll. Unione Mat. Ital. (8) 3-B (2000), 717--726. \href{https://iris.polito.it/retrieve/handle/11583/1397859/44328/BUMI_2000_8_3B_3_717_0.pdf}{Article}
\item
  D. Bazzanella, A. Languasco and A. Zaccagnini. \emph{Prime numbers in logarithmic intervals.} Trans. Amer. Math. Soc. 362 (2010), 2667--2684. \href{https://doi.org/10.1090/S0002-9947-09-05009-0}{Article}
\item
  J. Büthe. \emph{An analytic method for bounding \(\psi(x)\).} Math. Comp. 87 (2018), 1991--2009. \href{https://doi.org/10.1090/mcom/3264}{Article}
\item
  E. Carneiro, M. B. Milinovich and K. Soundararajan. \emph{Fourier optimization and prime gaps.} Comment. Math. Helv. 94 (2019), 533--568. \href{https://doi.org/10.4171/CMH/467}{Article}
\item
  D. Coppersmith. \emph{Small solutions to polynomial equations, and low exponent RSA vulnerabilities.} J. Cryptology 10 (1997), 233--260. \href{https://doi.org/10.1007/s001459900030}{Article}
\item
  M. Cully-Hugill and A. W. Dudek. \emph{An explicit mean-value estimate for the PNT in intervals.} arXiv:2206.00433v2 (2023). \href{https://arxiv.org/abs/2206.00433v2}{Version cited}
\item
  B. de Weger. \emph{Cryptanalysis of RSA with small prime difference.} Appl. Algebra Engrg. Comm. Comput. 13 (2002), 17--28. \href{https://doi.org/10.1007/s002000100088}{Article}
\item
  A. Gafni and T. Tao. \emph{On the number of exceptional intervals to the prime number theorem in short intervals.} Essential Number Theory 5 (2026), 221--241. \href{https://doi.org/10.2140/ent.2026.5.221}{Article}
\item
  D. A. Goldston, J. Pintz and C. Y. Yıldırım. \emph{Primes in tuples III. On the difference \(p_{n+\nu}-p_n\).} Funct. Approx. Comment. Math. 35 (2006), 79--89. \href{https://doi.org/10.7169/facm/1229442618}{Article}
\item
  L. Guth and J. Maynard. \emph{New large value estimates for Dirichlet polynomials.} Ann. of Math. 203 (2026), 623--675. \href{https://doi.org/10.4007/annals.2026.203.2.6}{Article}
\item
  D. Harvey and M. Hittmeir. \emph{A log-log speedup for exponent one-fifth deterministic integer factorisation.} Math. Comp. 91 (2022), 1367--1379. \href{https://doi.org/10.1090/mcom/3708}{Article}
\item
  D. R. Heath-Brown. \emph{The differences between consecutive primes, III.} J. London Math. Soc. (2) 20 (1979), 177--178. \href{https://doi.org/10.1112/jlms/s2-20.2.177}{Article}
\item
  D. R. Johnston. \emph{Improving bounds on prime counting functions by partial verification of the Riemann hypothesis.} Ramanujan J. 59 (2022), 1307--1321. \href{https://doi.org/10.1007/s11139-022-00616-x}{Article}
\item
  H. L. Montgomery and K. Soundararajan. \emph{Primes in short intervals.} Comm. Math. Phys. 252 (2004), 589--617. \href{https://doi.org/10.1007/s00220-004-1222-4}{Article}
\item
  T. Oliveira e Silva, S. Herzog and S. Pardi. \emph{Empirical verification of the even Goldbach conjecture and computation of prime gaps up to \(4\cdot10^{18}\).} Math. Comp. 83 (2014), 2033--2060. \href{https://doi.org/10.1090/S0025-5718-2013-02787-1}{Article}
\item
  J. B. Rosser and L. Schoenfeld. \emph{Approximate formulas for some functions of prime numbers.} Illinois J. Math. 6 (1962), 64--94. \href{https://doi.org/10.1215/ijm/1255631807}{Article}
\item
  S. Saad Eddin and Y. Suzuki. \emph{On the distribution of products of two primes.} J. Number Theory 214 (2020), 100--136. \href{https://doi.org/10.1016/j.jnt.2020.04.018}{Article}
\item
  J. Stadlmann. \emph{On the mean square gap between primes.} Accepted for publication in \emph{Mathematische Zeitschrift}. arXiv:2212.10867v2 (2026). \href{https://arxiv.org/abs/2212.10867v2}{Version cited}
\item
  \protect\phantomsection\label{f-sutherland}{}A. V. Sutherland. \emph{Verification files for the Lean proof of the Riemann Hypothesis}, 27 November 2026. \href{https://math.mit.edu/~drew/grh/}{Verification record}
\item
  T. Tao, T. Trudgian and A. Yang. \emph{New exponent pairs, zero density estimates, and zero additive energy estimates: a systematic approach.} arXiv:2501.16779 (2025). \href{https://arxiv.org/abs/2501.16779}{Paper} · \href{https://github.com/teorth/expdb/blob/e5010ca118ad2402771327354fff9ffb4c1e4d74/blueprint/src/chapter/zero_density_energy.tex}{Exponent database, Chapter 12, revision e5010ca}
\item
  \protect\phantomsection\label{f-prachar}{}D. A. Goldston and C. Y. Yıldırım. \emph{Primes in short segments of arithmetic progressions.} Canad. J. Math. 50 (1998), 563--580. \href{https://doi.org/10.4153/CJM-1998-031-9}{Article}
\item
  O. Järviniemi. \emph{On large differences between consecutive primes.} arXiv:2212.10965v2 (2022). \href{https://arxiv.org/html/2212.10965v2\#S1}{Theorem 1.1}
\item
  D. Ray. \emph{Sums of large prime gaps, the Guth--Maynard estimate, and Andrica\textquotesingle s conjecture.} SSRN preprint (2026). \href{https://doi.org/10.2139/ssrn.7591818}{Preprint}
\end{enumerate}
\end{document}